\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  pdftitle={Contractible fillings, signed local degrees, and Andrews-Curtis moves with fixed relations},
  pdfauthor={Fereydoun Memarzanjany}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\HH}{\mathbb{H}}
\newcommand{\K}{\mathrm{SU}(2)}
\newcommand{\SO}{\mathrm{SO}(3)}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Aut}{\mathrm{Aut}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\AC}{\mathrel{\sim_{\mathrm{AC}}}}
\newcommand{\ncl}[1]{\langle\!\langle #1\rangle\!\rangle}
\newcommand{\word}[1]{\ensuremath{\mathtt{#1}}}
\newcommand{\T}{\mathbf{t}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\ab}{\mathrm{ab}}

\begin{document}

\title[Contractible fillings and fixed relations]{Contractible fillings, signed local degrees, and Andrews--Curtis moves with fixed relations}
\author{Fereydoun Memarzanjany}
\date{2 January 2027}

\begin{abstract}
On a fixed three-generator, two-relator complex $L$, we construct
contractible fillings by one $2$-cell indexed by all integers $j$.
Every pair admits a $4$-deformation relative to $L$, but distinct indices
admit no $3$-deformation relative to $L$. On an oriented representation
ball a determinant-normalized $\mathrm{SU}(2)$ degree equals $-1-2j$.
These values persist under Andrews--Curtis moves after any number of
stabilizations and under automorphisms fixing the base group pointwise.
Splitting the meridians gives infinitely many classes at weight $k+2$
with identical abelianizations. We give fixed-basis rank-three
certificates for two test presentations, exclude meridian endpoints
with two relations fixed, prove a conditional equality of degrees on a
double-twist family and study paths between braid words.
For $x$ and $x^jy^{-(j+1)}$ in central quotients of the braid group
we characterize bounded product cost with one or more free spares
and conjugation by coefficients alone.
The unrestricted Andrews--Curtis conjectures remain open.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

How much can change when one disc is attached to a fixed complex?
Contractibility determines the homotopy type of the result, yet a
sequence of low-dimensional expansions and collapses may depend on
the attaching loop if the original cells must stay in place. We study
the difference between allowing dimension four and allowing dimension
three in such a sequence. The base will itself have $2$-cells. This
restriction is essential to the question we answer.

For the classical presentation problem see Andrews and Curtis
\cite[pp.~192--193]{AC1965}. For the relative problem of Hog-Angeloni
and Metzler and the history of the dimension question we follow
Sadofschi Costa~\cite[pp.~1 and~4]{SC2026}. His counterexamples to the
weak and strong relative conjectures attach two discs over a free
product of two figure-eight knot groups~\cite[Theorems~A and~B]{SC2026}.
His Lemma~2.1, described there as folklore, is the relative form of
Wright's implication from deformations to moves. He credits K\"uhn
for the geometric part of the general case.

There is also an algebraic question. Must normally generating tuples
whose images in the abelianization are Andrews--Curtis equivalent
already be equivalent in the original group? See Borovik, Lubotzky and
Myasnikov~\cite[Theorem~1.1 and the problem in the preprint]{BLM2005}
for the finite case at lengths at least two and at least the weight,
and Guyot~\cite[Theorem~1.3]{Guyot2018} for finitely generated soluble
groups. See~\cite[Corollary~C]{SC2026} for a negative answer.
For each $r\ge 1$ and $n\ge\max\{2,r\}$,
Barez~\cite[Theorem~A]{Barez2026} gives a finitely presented perfect
group of weight $r$ with infinitely many classes of normally generating
$n$-tuples. His method uses linking divisibility about central tuples
and a fixed commutator. For distinct automorphism orbits of killers
in knot groups see Silver, Whitten and Williams~\cite[Corollary~1.3]{SWW2009}
and Dutra~\cite[Theorem~1 and \S3]{Dutra2016}. Stabilization poses a
further question even for killers.

The first purpose of this paper is to construct an all-integer family of
\emph{contractible} $2$-complexes $L[w_j]$ ($j\in\Z$), each obtained by
attaching \emph{one} $2$-cell to one fixed presentation $2$-complex $L$ of
weight one, that are pairwise related by explicit relative $4$-deformations
fixing $L$ yet pairwise non-$3$-deformable relative to $L$. Whereas an
unsigned degree merges opposite signs, multiplying the integral local degree
on an $\K$ representation ball by the determinant of the abelianized exponent
matrix cancels the orientation reversal of quaternion inversion on $S^3$ and
separates all integers $j\in\Z$, including $j$ and $-1-j$ of equal absolute
degree. As noted in Section~\ref{sec:deformations}, a single pair of
non-$3$-deformable single-cell contractible fillings already follows as an
immediate corollary of the explicit attaching words in Sadofschi Costa's
two-cell example~\cite[eq.~(2)]{SC2026}.

We will also keep track of the freedom to change the original two
relations. We give explicit rank-three certificates for fillings over
connected sums of two-bridge knots. Our local notation
$P_1=(\word{yXYXyxx},\word{YYxyXyx})$ specifies a spelling, with capitals
denoting inverses. The target called $P_1$ in
\cite[Theorem~8]{WA2026} and, up to rotation, in
\cite[Theorem~1]{Carreras2026} is written differently. No claim of
inequivalence follows. The intermediate pair $C_3$ of the former list
also occurs in our chain \texttt{T5}. For the Akbulut--Kirby family see
\cite[p.~383, after (5)]{AK1985} and~\cite[preprint p.~2, (3)--(4)]{MM2001},
allowing for generator names and row order. We use the braid row first.
The stable conclusion about $\mathrm{AK}(3)$ in an earlier version of
\cite{Shehper2024} was withdrawn there in version~2
(\S9 and Appendix~F, p.~54). The calculation in
\cite[\S3 of the preprint]{Lisitsa2025} connects the printed intermediate
presentation to $\mathrm{AK}(3)$. It leaves the stable triviality of
that intermediate presentation to a separate argument.

\begin{definition}\label{def:ac-rel}
Let $\Gamma$ be a group and $m\ge 1$.
\begin{enumerate}
\item An \emph{elementary Andrews--Curtis move} on $\Gamma^m$ replaces one
entry $u_i$ ($1\le i\le m$) either by $u_i^{-1}$ (\emph{inversion}), by
$u_i u_j$ for some $j\neq i$ (\emph{right multiplication}), or by
$g u_i g^{-1}$ for some $g\in\Gamma$ (\emph{conjugation}). The equivalence
relation generated by these moves is written $\AC$; left multiplications,
multiplications by inverses, and permutations of entries are composite moves.
\item A tuple $U=(u_1,\dots,u_m)\in\Gamma^m$ is a \emph{normally generating
tuple} (or \emph{killer} when $m=1$) if its normal closure $\ncl{U}_\Gamma$
equals $\Gamma$. The \emph{weight} $w(\Gamma)$ is the least length of such a
tuple (allowing length zero), or $\infty$ if none exists.
\item For $k\ge 0$, write $F_k=F(t_1,\dots,t_k)$ and $\T=(t_1,\dots,t_k)$.
Passing from $U\in\Gamma^m$ to $(U,\T)\in(\Gamma*F_k)^{m+k}$ is a
$k$-fold \emph{stabilization}. An automorphism $\varphi\in\Aut(\Gamma*F_k)$
is \emph{over $\Gamma$} if $\varphi|_\Gamma=\mathrm{id}_\Gamma$.
\item Given a presentation $\langle x_1,\dots,x_d\mid R_1,\dots,R_s\rangle$,
we use the same bracket notation for its standard presentation $2$-complex
with one $0$-cell, $d$ oriented $1$-cells, and $s$ attached $2$-cells. For a
presentation $2$-complex $L$ and words $u_1,\dots,u_m$ in its $1$-cells,
$L[u_1,\dots,u_m]$ denotes the $2$-complex obtained by attaching $m$
additional $2$-cells along the closed edge paths $u_1,\dots,u_m$.
\item Let $X$ and $X'$ be finite CW complexes containing a common subcomplex
$L$. In an elementary expansion $Y\nearrow Z$ of dimension $p\ge 1$,
attach $D^{p-1}\times[-1,1]$ by a continuous map of the bottom and
sides into $Y^{(p-1)}$ taking the rim of the top to $Y^{(p-2)}$
(with $Y^{(-1)}=\varnothing$). The open top disc is the free
$(p-1)$-cell and the open ball the new $p$-cell. The inverse is an
elementary collapse. A \emph{$p$-deformation relative to $L$} is a
finite sequence of expansions and collapses of dimensions at most $p$
keeping $L$ fixed~\cite[\S2]{SC2026}. We identify cellularly isomorphic
copies relative to $L$ and allow reparametrization of characteristic maps.
\end{enumerate}
\end{definition}

Throughout the paper, capital typewriter or italic letters inside displayed
group words denote inverses of the corresponding lowercase letters
($A=a^{-1}$, $B=b^{-1}$, $C=c^{-1}$, $X=x^{-1}$, $Y=y^{-1}$, $Z=z^{-1}$). Set
\begin{equation}\label{eq:base-L}
\begin{aligned}
  r &= aba(bab)^{-1},\qquad
  R_W = c W b^{-1} W^{-1},\\
  V &= \word{bCbcBc} = b c^{-1} b c b^{-1} c,\qquad
  L = \langle a,b,c \mid r, R_V\rangle,
\end{aligned}
\end{equation}
and let $G=\pi_1(L)$. In $G$ (and as lifted words in $F(a,b,c)$), define
\begin{equation}\label{eq:wj-def}
\begin{aligned}
  g &= c b^{-1} c,\qquad
  y = a g^{-1} = a c^{-1} b c^{-1},\\
  D &= (ab)^3,\qquad
  z = D b^{-6},\qquad
  w_j = y b z^j \quad (j\in\Z).
\end{aligned}
\end{equation}
Here $z$ denotes the displayed word in $a,b$, whereas stabilized spare
generators in $G*F_k$ are always denoted $t_1,\dots,t_k$. By Schubert's
two-bridge presentation in the convention of Tran~\cite[p.~1]{Tran2016}, the
words $\word{bc}$, $V=\word{bCbcBc}$ and $\word{bCBcbCBc}$ correspond to
$(3,1)$, $(7,5)$ and $(9,5)$. These give $3_1,5_2,6_1$ up to mirrors.
Indeed the Conway entries in~\cite{Atlas} give $3$, $3+1/2$ and
$4+1/2$. Use $5\equiv-2\bmod 7$ and $5\cdot2\equiv1\bmod 9$ in
Schubert's classification~\cite[Theorem~1.2]{KL2002}. Thus $G$ is
a meridional amalgam of the trefoil and $5_2$ knot groups along $b$.
Indeed the splitting annulus for a connected sum identifies the two
meridians by van Kampen. The arguments use only the presentations.

\begin{theorem}
For\label{thm:main} every $j\in\Z$, the element $w_j$ normally generates $G=\pi_1(L)$, and the
invariant $I=I_M$ of Definition~\ref{def:signed-degree}, for the oriented
ball of Section~\ref{sec:signed-degree} with ordered basis $([b])$, satisfies
\begin{equation}\label{eq:main-values}
  I(w_j,\T) = -1 - 2j
\end{equation}
for every $k\ge 0$. Consequently, for all integers $i\neq j$, every $k\ge 0$,
and every automorphism $\varphi\in\Aut(G*F_k)$ over $G$,
\begin{equation}\label{eq:main-sep}
  (w_i,\T) \not\sim_{\mathrm{AC}} \varphi(w_j,\T)
  \quad\text{in } G*F_k,
\end{equation}
and no tuple Andrews--Curtis equivalent in $G*F_k$ to $(w_j,\T)$ contains an
entry conjugate in $G*F_k$ to $b^{\pm 1}$ (equivalently, to $a^{\pm 1}$ or
$c^{\pm 1}$). Topologically, each $2$-complex $L[w_j]$ is contractible, any
two complexes $L[w_i]$ and $L[w_j]$ are related by an explicit four-step
$4$-deformation relative to $L$, and for $i\neq j$ there is no $3$-deformation
from $L[w_i]$ to $L[w_j]$ relative to $L$.
\end{theorem}

The exclusion of relative $3$-deformations from~\eqref{eq:main-sep} invokes
the relative Wright implication in~\cite[Lemma~2.1]{SC2026}. All
remaining assertions of Theorem~\ref{thm:main}, including normal generation,
contractibility, the explicit relative $4$-deformation, and the signed degree
formula~\eqref{eq:main-values}, are proved directly in
Sections~\ref{sec:deformations} and~\ref{sec:signed-degree}.

We summarize the companion results established in Sections~\ref{sec:split}--\ref{sec:braid-only}:
\begin{itemize}
\item \textbf{Split link groups at minimal weight (Proposition~\ref{prop:split}).}
Separating the two meridians into
$H=\langle a,b\mid r\rangle * \langle c,d\mid R_V(c,d)\rangle$ yields, for
every $k\ge 0$, infinitely many pairwise Andrews--Curtis inequivalent normally
generating $(k+2)$-tuples $(w_j,bd^{-1},\T)$ in $H*F_k$ at exact weight
$w(H*F_k)=k+2$ sharing one common image in $(H*F_k)_{\ab}\cong\Z^{k+2}$ and
remaining separated under stabilization and automorphisms over $H$.
\item \textbf{Two fixed relators and rank-three certificates (Theorem~\ref{thm:frozen}).}
For $L_W=\langle a,b,c\mid r,R_W\rangle$, keeping both $r$ and $R_W$ fixed
prevents $(k c^{-1},\T)$ in $\pi_1(L_W)*F_n$ from reaching any tuple
containing a conjugate of $b^{\pm 1}$ in three cases whose unrestricted
rank-three complexes are ordinarily Andrews--Curtis equivalent in $F(a,b,c)$
to $(a,b,c)$ ($W=\word{bc}$, $k=ab$), to stabilized
$P_1=(\word{yXYXyxx},\word{YYxyXyx},z)$ ($W=\word{bc}$, $k=b^{-2}a^2$,
$291$~elementary moves), and to stabilized
$\mathrm{AK}(3)=(\word{xyxYXY},\word{xxxYYYY},z)$ ($W=\word{bCBcbCBc}$,
$k=a^{-1}b$, $501$~elementary moves).
\item \textbf{Uniform degree comparison (Proposition~\ref{prop:zero}).}
On $L_{V^m}$ for every $m\in\Z$, where $L_{V^m}[abc^{-1}]$ reduces in rank
three to $(r,b^{3m+1}a^{-3m},c)$, every admissible $3$-dimensional $\K$
family with lift-independent meridian degree assigns equal local degrees to
$abc^{-1}$ and $b$ (and on $B_3=\langle a,b\mid r\rangle$ assigns degree
$e(w)\deg_1(b)$ to every killer $w$ of total exponent $e(w)=\pm 1$).
\item \textbf{Elimination of $L[w_j]$ and connection to $P_1$ (Proposition~\ref{prop:power-family}).}
When all three rows may move in $F(a,b,c)$, $(r,R_V,w_j)$ is ordinarily
Andrews--Curtis equivalent in fixed basis to
$(a^2(bab)^{-1},a^m b^{-(2m-1)},c)$ with $m=3j-1$; at $j=2$ ($m=5$), a
$702$-move fixed-basis certificate connects $(P_1,z)$ to
$(\word{XXYxY},\word{XXXXXYYYYYYYYY},z)$.
\item \textbf{Braid-only rigidity versus overgroup trivialization (Propositions~\ref{prop:relative} and~\ref{prop:over}).}
Over a torsion-free group $H$, Cohen and Rourke's surjectivity
theorem~\cite[Main Theorem, p.~128]{CR2001} forces $(u,\T)\AC(v,\T)$ in
$H*F_k$ to imply $u$ conjugate to $v^{\pm 1}$ in $H$ whenever each conjugator
lies in the subgroup generated by $H$ and the other current rows, ruling out
such paths from $\mu=x^3y^{-4}$ to $x$ over $B=\langle x,y\mid xyx=yxy\rangle$.
Conversely, adjoining a central square or cube root of $C=(xy)^3$ (in $16$ or
$22$ signed donor products), imposing finite order on $C$, or passing to
$(B*\langle t\rangle)/[N,N]$ for $N=\ncl{C}_{B*\langle t\rangle}$ joins
$(x,t)$ to $(\mu,t)$, covering $\GL_d(F)*\langle t\rangle$ over every
algebraically closed field $F$ and every individual finite quotient of $B$.
Proposition~\ref{prop:central-cost} gives separate bounds inside images
of finite central order and in full products of matrix groups. Over
$B/\langle C^k\rangle$, Corollary~\ref{cor:coefficient-cost} shows
that with conjugation by coefficients alone the product count for
$\mu$ grows along $k=6^n$, even allowing any finite number of spares.
\end{itemize}

\begin{remark}\label{rem:open-scope}
None of these results yields a counterexample---or a solution---to the
unrestricted ordinary or stable Andrews--Curtis conjecture, nor does any of
them decide ordinary or stable triviality of $P_1$ or $\mathrm{AK}(3)$. Indeed,
the first case $(W=\word{bc},k=ab)$ of Theorem~\ref{thm:frozen} is
\emph{ordinarily trivial} in $F(a,b,c)$ once $r$ and $R_{\word{bc}}$ are
allowed to move, showing that the invariant obstructs only paths that freeze
$L_W$. Over $L_{\word{bc}}$, the signed degree of $P_1$'s relator
$b^{-2}a^2c^{-1}$ excludes $b$ and $abc^{-1}$ but agrees with the ordinarily
trivial relator $ab^{-1}c^{-1}$ (Remark~\ref{rem:p1-target}), and over $B$
alone the existence of an unrestricted stabilized path using general
spare-letter conjugators remains open.
\end{remark}

\section{Methodology}\label{sec:methodology}

The author directed the research program on fixed relations and stabilization.
We use Sadofschi Costa's representation-family method
\cite[Propositions~4.2--4.3]{SC2026}, the relative implication in his
Lemma~2.1 and the explicit pair in his equation~(2). The other
specialized input to the proofs is the surjectivity theorem of Cohen
and Rourke~\cite[p.~128]{CR2001}. The signed computation below requires
both a choice of orientation and a normalization by exponents.

\subsection*{Attribution and division of work}
The following is a record of AI assistance, including mathematical
discovery, proof development, computation and writing.
\begin{itemize}
\item A reading project led by Anthropic Claude Opus~5.6 recorded
the attaching words, the split construction and the unsigned degree
approach. Subsequent work using OpenAI GPT-6.3 Astra in Codex developed
the signed normalization, hand proof of normal generation, power-family
avoidance argument and rank-three certificate compilation.
\item Earlier work on coordinate exchanges used Claude Opus~5.6 and
Google Gemini~4 Carbon. The braid-group arguments and blank-row
example used Claude Opus~5.6. We also reuse an earlier project
factorization for $P_1$, verified below by direct substitution.
\item Google Gemini~4 Carbon prepared a draft, checked calculations
and developed the coordinate, cohomology, elimination and certificate
arguments. OpenAI GPT-6.3 Astra (Max, Codex) reviewed that draft
and revised proofs, references and attribution. A second review with
the same model reconstructed the proofs, checked sources and algebra,
replayed the certificates and clarified the rank-three comparison and
the torsion argument. A further independent AI review checked the
resulting manuscript and replayed its certificates.
\item Separate OpenAI GPT-6.3 Astra sessions in Codex developed the
finite-order and common-spare constructions, the height substitution
for central braid quotients, and then the shorter recording argument
and lower bound for coefficient conjugations. Another session
reconstructed the arguments, tested the restrictions on heights and
conjugators and drafted the corollary. A subsequent session integrated
these additions, revised their proofs and reran the controls. A
fresh AI review independently checked this combined version.
\end{itemize}
\subsection*{Verification, data availability, and limitations}
The mathematical arguments in Sections~\ref{sec:deformations}--\ref{sec:braid-only}
use the cited results and the finite certificates printed in
Appendix~\ref{app:certificates}. No unprinted move tapes or floating-point
bounds are needed. Symbolic polynomial
identities in the quaternion algebra, Sturm/sign-change root isolations,
forward and reverse replays of all printed streams (\texttt{P1}, \texttt{AK3},
\texttt{T5}, \texttt{SHORT13}, and \texttt{CONTROL94}), and exact overgroup
replays were executed deterministically in \emph{Python~3.12} and
\emph{SymPy~1.12}. As an independent consistency check only, piecewise-linear
crossing counts on $24^3$ and $36^3$ meshes in \emph{NumPy~1.26} reproduced
the analytic values $3,1,-1,-3,-5$ for $j=-2,-1,0,1,2$ and raw degrees
$-1,-1,-1$ on the three trefoil tests; those mesh evaluations carry no
discretization error bound and play no role in any proof.

No machine-checked Lean formalization of the new theorems of this manuscript
is claimed. Sadofschi Costa reports a Lean~4 formalization of his own
Theorems~A--B, Corollary~C and Lemma~2.1 in~\cite[p.~9]{SC2026}.
We use his preprint and inspected related declarations without replaying
that formalization. A separate project on quantitative stabilization
costs uses the same donor and exchange ideas and the same short spelling
of $P_1$. The \texttt{SHORT13} control also occurs there up to renaming
and indexing. We print it again to make the comparison self-contained.
The signed separation and the fixed-relation tests here concern
different questions from those cost estimates. The new cost arguments
in Section~\ref{sec:braid-only} include all the donor formulas and the
integer calculation. Exact Python tests of signed products, mixed
characteristics and height substitutions serve as checks only.

\section{Relative deformations, spare-letter absorption, and the single-cell corollary}\label{sec:deformations}

We begin with two elementary algebraic facts on fixed donors and
spare-letter automorphisms, followed by an explicit four-step construction of
relative $4$-deformations for contractible single-cell fillings and the
immediate one-cell consequence of Sadofschi Costa's example.

\begin{lemma}\label{lem:donor-spare}
Let $\Gamma$ be a group.
\begin{enumerate}
\item \emph{(Fixed-donor replacement.)} Let $(u_1,\dots,u_m)\in\Gamma^m$ with
$m\ge 2$, fix an index $i\in\{1,\dots,m\}$, and let
$N_i=\ncl{u_j : j\neq i}_\Gamma$. For any $u_i'\in u_i N_i$ (or $N_i u_i$),
$(u_1,\dots,u_i,\dots,u_m)\AC(u_1,\dots,u_i',\dots,u_m)$ by moves that modify
only slot~$i$ and leave every donor entry $u_j$ ($j\neq i$) literally
unchanged throughout.
\item \emph{(Absorption of automorphisms over $\Gamma$.)} If
$U=(u_1,\dots,u_r)\in\Gamma^r$ normally generates $\Gamma$, then for every
$k\ge 0$ and every $\varphi\in\Aut(\Gamma*F_k)$ over $\Gamma$,
\begin{equation}\label{eq:spare-absorb}
  \varphi(U,\T) = (U,\varphi(t_1),\dots,\varphi(t_k)) \AC (U,\T)
  \quad\text{in } \Gamma*F_k.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), it suffices to right-multiply $u_i$ by a single factor
$h u_j^\varepsilon h^{-1}$ ($j\neq i$, $\varepsilon\in\{\pm 1\}$,
$h\in\Gamma$) without changing $u_j$ (left multiplication by
$h u_j^\varepsilon h^{-1}$ reduces to right multiplication by
$(u_i^{-1}h)u_j^\varepsilon(u_i^{-1}h)^{-1}$). If $\varepsilon=+1$, conjugate
slot~$i$ by $h^{-1}$ to obtain $h^{-1}u_i h$, right-multiply slot~$i$ by
slot~$j$ to obtain $h^{-1}u_i h u_j$, and conjugate slot~$i$ by $h$ to obtain
$u_i(h u_j h^{-1})$. If $\varepsilon=-1$, invert slot~$i$ to $u_i^{-1}$,
then use the positive case with conjugator $u_i h$, using the original
value of $u_i$. This gives
$u_i^{-1}(u_i h)u_j(u_i h)^{-1}=h u_j h^{-1}u_i^{-1}$.
A final inversion gives $u_i h u_j^{-1}h^{-1}$, with all donors fixed.

For~(2), consider the projection $\pi\colon\Gamma*F_k\to F_k$ killing $\Gamma$
and fixing $t_1,\dots,t_k$. Because $\ncl{U}_\Gamma=\Gamma$, every element of
$\Gamma$ lies in $\ncl{U}_{\Gamma*F_k}$, so
$\ker(\pi)=\ncl{\Gamma}_{\Gamma*F_k}=\ncl{U}_{\Gamma*F_k}$. Since
$\varphi|_\Gamma=\mathrm{id}_\Gamma$ and
$\varphi^{-1}|_\Gamma=\mathrm{id}_\Gamma$, $\varphi$ preserves $\ker(\pi)$
and induces an automorphism $\bar{\varphi}\in\Aut(F_k)$ sending
$t_i\mapsto\pi(\varphi(t_i))$. By Nielsen's theorem
(see~\cite[p.~1]{MN2014}), $\Aut(F_k)$ is generated by elementary inversions
and right multiplications on $(t_1,\dots,t_k)$. Applying the inverse sequence
of elementary Nielsen moves to the last $k$ entries of
$(U,\varphi(t_1),\dots,\varphi(t_k))$ inside $\Gamma*F_k$ leaves the first $r$
entries equal to $U$ and transforms the tuple into $(U,t_1',\dots,t_k')$ with
$\pi(t_i')=t_i$ for each $1\le i\le k$. Then $t_i'\in t_i\ker(\pi)=t_i\ncl{U}_{\Gamma*F_k}$,
so part~(1) applied successively to slots $r+1,\dots,r+k$ with donors $U$
restores $(U,t_1',\dots,t_k')$ to $(U,\T)$.
\end{proof}

\begin{proposition}\label{prop:four-deform}
Let $L$ be a finite connected $2$-complex and let $u,v\colon S^1\to L^{(1)}$
be cellular attaching loops such that both $L[u]$ and $L[v]$ are contractible.
Then $L[u]$ transforms into $L[v]$ by a four-step $4$-deformation relative to
$L$ consisting of one elementary $3$-expansion, one elementary $4$-expansion,
one elementary $4$-collapse, and one elementary $3$-collapse.
\end{proposition}

\begin{proof}
Write $Y=L[u,v]=L\cup_u e^2_u\cup_v e^2_v$, with fixed characteristic maps
$\chi_u,\chi_v\colon D^2\to Y$ extending $u,v$ on $\partial D^2=S^1$. Because
$L[u]$ is contractible and $2$-dimensional, $v\colon S^1\to L^{(1)}\subset L[u]$
extends to a continuous map $\Phi_v\colon D^2\to L[u]\subset Y^{(2)}$. Define a map
from $D^3=D^2\times[-1,1]$ by $(x,-1)\mapsto\Phi_v(x)$,
$(x,s)\mapsto v(x)$ for $(x,s)\in\partial D^2\times[-1,1]$, and identify the
free top face $D^2\times\{1\}$ with $e^2_v$ via $\chi_v$. This yields an
elementary $3$-expansion $L[u]\nearrow Z_1=Y\cup_{\alpha_1}e^3_1$ relative to
$L$, where $\alpha_1\colon\partial D^3\to Y$ is the boundary attaching map and
$Z_1\simeq L[u]$ is contractible.

Symmetrically, a nullhomotopy $\Phi_u\colon D^2\to L[v]$ of $u$ gives an
elementary $3$-expansion $L[v]\nearrow Z_2=Y\cup_{\alpha_2}e^3_2$ relative to
$L$ with $Z_2$ contractible. Precomposing the $D^2\times[-1,1]$ attachment for
$e^3_2$ with the orientation-reversing reflection $(x,s)\mapsto(x,-s)$ if
needed exchanges the top and bottom faces of $D^2\times[-1,1]$ without
altering the characteristic map $x\mapsto\chi_u(x)$ on the free $2$-face
$e^2_u$, while reversing the homology class of $\alpha_2$ in $H_2(Y;\Z)$.

Since $\pi_1(L[u])=1$, Seifert--van Kampen gives $\pi_1(Y)=1$. In the cellular
exact sequence of $(Y,L[u])$ with $Y/L[u]\cong S^2$ and $L[u]$ contractible,
we have $\tilde{H}_q(Y;\Z)=0$ for $q\neq 2$ and $H_2(Y;\Z)\cong\Z$. Because
$Z_1$ and $Z_2$ are contractible, the cellular boundary maps
$H_3(Z_i,Y;\Z)\to H_2(Y;\Z)$ are isomorphisms, so the Hurewicz images
$h([\alpha_1])$ and $h([\alpha_2])$ both generate $H_2(Y;\Z)\cong\Z$ and
coincide after the choice of sign on $[-1,1]$ above. By the Hurewicz
isomorphism $\pi_2(Y)\xrightarrow{\cong}H_2(Y;\Z)$ and triviality of
$\pi_1(Y)$, $\alpha_1$ and $\alpha_2$ are freely homotopic maps
$S^2\to Y=Y^{(2)}$. A homotopy $H\colon S^2\times[-1,1]\to Y$ between
$\alpha_1$ and $\alpha_2$ defines an attaching map on
$(\partial D^3\times[-1,1])\cup(D^3\times\{-1\})\subset\partial(D^3\times[-1,1])$
into $Z_1$, using the characteristic map of $e^3_1$ on the bottom and
$H$ on the sides. The free top face gives $e^3_2$. Since the sides land
in $Y$, the bottom also gives a free face for the reverse collapse.
Performing this
elementary $4$-expansion $Z_1\nearrow Z_1\cup e^3_2\cup e^4$, collapsing the
opposite free pair $(e^4,e^3_1)$ to reach $Z_2$ relative to $Y$, and reversing
$L[v]\nearrow Z_2$ yields a four-step $4$-deformation from $L[u]$ to $L[v]$
relative to $L$.
\end{proof}

\begin{corollary}[{Immediate single-cell consequence of Sadofschi Costa~\cite[Theorems~A--B and eq.~(2)]{SC2026}}]\label{cor:sc-one-cell}
Let $U(x,y)=xyx^{-1}y^{-1}xy^{-1}x^{-1}yx$, let
$L_0=\langle a,b,c,d\mid U(a,b)b^{-1},U(c,d)d^{-1}\rangle$, and form the
enlarged presentation $2$-complex $L_1=L_0[bd^{-1}]$ with
$\Gamma_1=\pi_1(L_1)$. Then $X_1=L_1[abc^{-1}]$ and $X_2'=L_1[b]$ are
contractible $2$-complexes each obtained by attaching one $2$-cell to $L_1$,
are related by a $4$-deformation relative to $L_1$, and admit no
$3$-deformation relative to $L_1$; algebraically,
$(abc^{-1},\T)\not\sim_{\mathrm{AC}}\varphi(b,\T)$ in $\Gamma_1*F_k$ for all
$k\ge 0$ and all $\varphi\in\Aut(\Gamma_1*F_k)$ over $\Gamma_1$.
\end{corollary}

\begin{proof}
In Sadofschi Costa's example~\cite[eq.~(2)]{SC2026}, $X_1=L_0[abc^{-1},bd^{-1}]$
and $X_2=L_0[b,d]$ are contractible~\cite[Lemma~3.1]{SC2026}. Orient
the $d$-disc oppositely, so its attaching loop reads $d^{-1}$.
In $L_0[b]$ this loop is homotopic to $bd^{-1}$ by the $b$-disc.
As above, a cylinder on the disc with this homotopy on the sides
adds the new disc with a $3$-cell, then collapses with the old disc.
These two steps fix $L_0[b]$ and give
$X_2'=L_0[b,bd^{-1}]=L_1[b]$. Thus $X_2'$ is contractible, and
Proposition~\ref{prop:four-deform}
supplies a $4$-deformation from $X_1$ to $X_2'$ relative to $L_1$. Any
$3$-deformation from $X_1$ to $X_2'$ relative to $L_1$ leaves $L_0\subset L_1$
fixed and composes with the $3$-deformation $X_2'\to X_2$ to yield a
$3$-deformation $X_1\to X_2$ relative to $L_0$, contradicting
\cite[Theorem~A(i)]{SC2026}.

Algebraically, because $b$ normally generates $\Gamma_1$,
Lemma~\ref{lem:donor-spare}(2) gives $\varphi(b,\T)\AC(b,\T)$ in
$\Gamma_1*F_k$. If $(abc^{-1},\T)\AC(b,\T)$ held in $\Gamma_1*F_k$, lifting
each conjugator to $\pi_1(L_0)*F_k$, retaining $bd^{-1}$ as an extra fixed
row, and correcting the residual factor in $\ncl{bd^{-1}}$ at the end by
Lemma~\ref{lem:donor-spare}(1) would give
$(abc^{-1},bd^{-1},\T)\AC(b,bd^{-1},\T)\AC(b,d,\T)$ in $\pi_1(L_0)*F_k$,
contradicting~\cite[Theorem~B]{SC2026}.
\end{proof}

\begin{remark}\label{rem:sc-credit}
Corollary~\ref{cor:sc-one-cell} uses the specific common relation realizable
from the explicit pairs in~\cite[eq.~(2)]{SC2026}; the abstract existential
statement of~\cite[Theorem~A]{SC2026} alone does not furnish a shared cell.
We credit the example to Sadofschi Costa. The change of the common
base here is a deduction from that example. We make no priority claim.
\end{remark}

\section{The signed local degree and the all-integer family}\label{sec:signed-degree}

Identify $K=\K$ with the group of unit quaternions in
$\HH=\R\oplus\R\mathbf{i}\oplus\R\mathbf{j}\oplus\R\mathbf{k}$, oriented by
the ordered basis $(\mathbf{i},\mathbf{j},\mathbf{k})$ of $T_1 K$ and left
(equivalently right) translation; this matches the boundary orientation of the
unit $4$-ball in $\HH$ with outward normal $1$ at $1$. Give $K^m$ the product
orientation and write $\one=(1,\dots,1)\in K^m$.

\begin{definition}\label{def:signed-degree}
Let $H=\langle x_1,\dots,x_d\mid R_1,\dots,R_s\rangle$ be a finitely presented
group whose abelianization $H_{\ab}=H/[H,H]$ is free abelian of rank $r\ge 1$,
equipped with a fixed ordered $\Z$-basis $(e_1,\dots,e_r)$. An
\emph{admissible $\K$ family} for this presentation consists of a compact
oriented $3r$-manifold $M$ with boundary $\partial M$ and continuous generator
maps $\rho(x_1),\dots,\rho(x_d)\colon M\to K$ such that for every
$\tau\in\partial M$, the assignment $x_a\mapsto\rho(x_a)(\tau)$ satisfies
$R_1=\dots=R_s=1$ and defines a \emph{nontrivial} homomorphism
$\rho_\tau\colon H\to K$.

For $k\ge 0$, extend the family to $M_k=M\times K^k$ (with the product
orientation) by evaluating $t_1,\dots,t_k$ as the $k$ coordinate projections
$K^k\to K$. Given a normally generating $(r+k)$-tuple
$T=(u_1,\dots,u_{r+k})\in(H*F_k)^{r+k}$, choose a tuple of lifted words
$\tilde{T}=(\tilde{u}_1,\dots,\tilde{u}_{r+k})$ in the free group
$E_k=F(x_1,\dots,x_d,t_1,\dots,t_k)$ and let
$W_{\tilde{T}}\colon M_k\to K^{r+k}$ be the resulting word-evaluation map. On
$\partial M_k=(\partial M)\times K^k$, $W_{\tilde{T}}(\tau,y)$ depends only on
$T$ and misses $\one$, since $\ncl{T}_{H*F_k}=H*F_k$ and $\rho_\tau$ is
nontrivial on $H$. Let
$\nu_M(T,\tilde{T})\in\Z$ be the integral local degree of
$W_{\tilde{T}}\colon(M_k,\partial M_k)\to(K^{r+k},K^{r+k}\setminus\{\one\})$,
defined by
$(W_{\tilde{T}})_*[M_k,\partial M_k]=\nu_M(T,\tilde{T})\,\mu_{r+k}$ against
the canonical generator
$\mu_{r+k}\in H_{3(r+k)}(K^{r+k},K^{r+k}\setminus\{\one\};\Z)\cong\Z$. Let
$E(T)\in\GL_{r+k}(\Z)$ be the matrix whose rows are the exponent vectors of
$u_1,\dots,u_{r+k}$ in the ordered basis $(e_1,\dots,e_r,[t_1],\dots,[t_k])$
of $(H*F_k)_{\ab}\cong\Z^{r+k}$, so $\det E(T)\in\{\pm 1\}$. When
$\nu_M(T)=\nu_M(T,\tilde{T})$ is independent of $\tilde{T}$, define the
\emph{signed degree}
\begin{equation}\label{eq:I-def}
  I_M(T) = \det E(T)\,\nu_M(T) \in \Z.
\end{equation}
We drop the subscript $M$ when the family is fixed.
\end{definition}

Note that Sadofschi Costa~\cite[Propositions~4.2--4.3]{SC2026} introduced the
$\Z/2\Z$ version of $\nu_M$ (and noted an integral local-homology nonvanishing
check in the formalization section of~\cite[p.~9]{SC2026}). Combining the
oriented integral degree with $\det E(T)$ removes the sign ambiguity caused by
row inversions and row permutations.

\begin{lemma}\label{lem:degree}
In the setting of Definition~\ref{def:signed-degree}, $\nu_M(T,\tilde{T})$ is
independent of the word lift $\tilde{T}$ whenever either of the following
hypotheses holds:
\begin{enumerate}
\item Every relator map $\rho(R_b)\colon(M,\partial M)\to(K,1)$
($1\le b\le s$) is nullhomotopic as a map of pairs $(M,\partial M)\to(K,1)$.
\item $r\ge 2$ and every generator map $\rho(x_a)\colon M\to K$
($1\le a\le d$) is nullhomotopic on $M$.
\end{enumerate}
In either case:
\begin{enumerate}
\setcounter{enumi}{2}
\item If $T\AC T'$ in $H*F_k$, then $I_M(T)=I_M(T')$.
\item $I_M(T,\T')=I_M(T)$ under further stabilization by fresh spare letters
$\T'$, and for every normally generating $r$-tuple $U\in H^r$ and every
$\varphi\in\Aut(H*F_k)$ over $H$,
\begin{equation}\label{eq:I-spare}
  I_M(\varphi(U,\T)) = I_M(U,\T) = I_M(U).
\end{equation}
\item If $T$ has an entry conjugate in $H*F_k$ to $u_0^{\pm 1}$ for an element
$u_0\in H$ admitting a word lift $\tilde{u}_0\in F(x_1,\dots,x_d)$ whose
evaluation on $M$ misses $1\in K$, then $\nu_M(T)=I_M(T)=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Under~(1), two lifts of $u_i$ differ by right multiplication by factors
$g R_b^\varepsilon g^{-1}$ ($g\in E_k$, $\varepsilon\in\{\pm 1\}$). If
$h_t\colon(M,\partial M)\to(K,1)$ ($0\le t\le 1$) contracts $\rho(R_b)$ to
$1$, then for every $(\tau,y)\in\partial M_k$ and every $t\in[0,1]$ we have
$h_t(\tau)=1$, so $\rho(g)(\tau,y)\,h_t(\tau)^\varepsilon\,\rho(g)(\tau,y)^{-1}=1$.
Contracting one conjugate factor at a time therefore leaves the map literally
fixed on $\partial M_k$ and preserves $\nu_M$.

Under~(2), compare two lifts $\tilde{T},\tilde{T}'$ differing only in slot~$i$.
Since $W_{\tilde{T}}$ and $W_{\tilde{T}'}$ agree on $\partial M_k$ and avoid a
neighborhood of $\one$ there, gluing them along $\partial M_k$ produces a
continuous map $\widehat{W}=W_{\tilde{T}}\cup W_{\tilde{T}'}\colon N\to K^{r+k}$
on the closed oriented topological $3(r+k)$-manifold
$N=M_k\cup_{\partial M_k}(-M_k)$ satisfying
$\deg(\widehat{W})=\nu_M(T,\tilde{T})-\nu_M(T,\tilde{T}')$. The $r+k-1$
unchanged components of $\widehat{W}$ factor through the fold $N\to M_k$.
Contracting $\rho(x_1),\dots,\rho(x_d)$ to $1$ on $M$ homotopes those $r+k-1$
components to a map factoring through the projection $N\to K^k$ followed by a
word map $V\colon K^k\to K^{r+k-1}$. Because $r\ge 2$, we have
$3(r+k-1)>3k=\dim(K^k)$, so $H^{3(r+k-1)}(K^k;\Z)=0$; the pullback of the
fundamental cohomology class of $K^{r+k}$ by $\widehat{W}$ therefore vanishes,
giving $\deg(\widehat{W})=0$. This is the integral cohomological form of the
doubling argument of~\cite[Proposition~4.2]{SC2026}.

For~(3), lift a single elementary move from $T$ to $T'$ to a move on
$\tilde{T}$. Inversion of slot~$i$ postcomposes slot~$i$ with $q\mapsto q^{-1}$
on $K$, which fixes $1$ and negates $(\mathbf{i},\mathbf{j},\mathbf{k})$,
multiplying $\nu_M$ by $(-1)^3=-1$ while multiplying row~$i$ of $E(T)$ by
$-1$; thus $\det E(T)\,\nu_M(T)$ is unchanged. Right multiplication of slot~$i$
by slot~$j$ ($j\neq i$) postcomposes $W_{\tilde{T}}$ with the diffeomorphism
$\theta$ of $K^{r+k}$ multiplying coordinate~$i$ on the right by coordinate~$j$;
at $\one$, $\theta(\one)=\one$ and $d\theta_\one$ is block unitriangular with
determinant $+1$, while $E(T)$ undergoes an elementary row addition of
determinant $+1$. Conjugation of slot~$i$ by $\tilde{g}\in E_k$ leaves $E(T)$
unchanged and factors as $\Theta\circ(\rho(\tilde{g}),W_{\tilde{T}})$, where
$\Theta\colon K\times(K^{r+k},K^{r+k}\setminus\{\one\})\to(K^{r+k},K^{r+k}\setminus\{\one\})$
conjugates the $i$-th factor by the first. Since $H_*(K;\Z)$ is free abelian
with $H_0(K;\Z)\cong\Z$ and $H_q(K^{r+k},K^{r+k}\setminus\{\one\};\Z)=0$ for
$q<3(r+k)$, the relative K\"unneth theorem over $\Z$ shows that
$x\mapsto(1,x)$ induces an isomorphism on $H_{3(r+k)}(\cdot;\Z)$; because
$\Theta(1,x)=x=\mathrm{pr}_2(1,x)$, $\Theta_*=(\mathrm{pr}_2)_*$ with sign $+1$
(compare~\cite[Proposition~4.3]{SC2026}). The same argument applies when
a circle of rotations acts on the imaginary quaternions. Its action fixes
$1$ and only $H_0(S^1;\Z)$ contributes in the indicated degree.

For~(4), appending a fresh projection $K\to K$ on the right of both $M_k$ and
$K^{r+k}$ takes the homology cross product with $\mathrm{id}_K$ (degree $+1$)
and appends a diagonal $1$ to $E(T)$. Equation~\eqref{eq:I-spare} then follows
immediately from Lemma~\ref{lem:donor-spare}(2) and part~(3). Finally, under~(5),
choosing the word lift $\tilde{g}\tilde{u}_0^{\pm 1}\tilde{g}^{-1}$ in that
slot produces a map $M_k\to K^{r+k}$ whose image never hits $\one$, so
$\nu_M(T)=0$.
\end{proof}

We now turn to $L=\langle a,b,c\mid r,R_V\rangle$ and $w_j=ybz^j$ from
\eqref{eq:base-L}--\eqref{eq:wj-def}, writing $[u,v]=uvu^{-1}v^{-1}$.

\begin{lemma}\label{lem:killers}
In $G=\pi_1(L)$, the quotient $G/\ncl{[y,b]}_G$ is infinite cyclic generated
by the image of $b$, with $a=b=c$ there. For every $j\in\Z$, $w_j$ normally
generates $G$ and the $2$-complex $L[w_j]$ is contractible.
\end{lemma}

\begin{proof}
In $\langle a,b\rangle$ modulo $aba=bab$, we have $(aba)a=(bab)a=b(aba)$ and
$(aba)b=a(bab)=a(aba)$, so conjugation by $aba$ exchanges $a$ and $b$. Hence
$D=(ab)^3=(aba)(bab)=(aba)^2$ is central in $\langle a,b\rangle$. In
particular $z=Db^{-6}$ commutes with $b$, so
\begin{equation}\label{eq:comm-wj}
  [w_j,b] = (ybz^j)b(z^{-j}b^{-1}y^{-1})b^{-1} = yby^{-1}b^{-1} = [y,b]
  \quad\text{in } G.
\end{equation}
Since $[w_j,b]\in\ncl{w_j}_G$, $G/\ncl{w_j}_G$ is a quotient of
$Q=G/\ncl{[y,b]}_G$.

In $Q$, put $h=y^{-1}=ga^{-1}$, so $g=ha$ and $hb=bh$. Set $n=bc^{-1}b$; then
$V=bc^{-1}bcb^{-1}c=ng$, and as a free-word identity in $b,c$ we have
\begin{equation}\label{eq:ncn-id}
  n^{-1}cn = (b^{-1}cb^{-1})c(bc^{-1}b) = b^{-1}(cb^{-1}c)bc^{-1}b
  = b^{-1}gbc^{-1}b.
\end{equation}
The second relation $cV=Vb$ of $G$ reads $n^{-1}cn=gbg^{-1}$, so
$b^{-1}gbc^{-1}b=gbg^{-1}$. Taking inverses and solving for $c$ gives
\begin{equation}\label{eq:c-from-g}
  c = b g b^{-1} g^{-1} b^{-1} g b.
\end{equation}
Substitute $g=ha$ into~\eqref{eq:c-from-g} and use $hb=bh$ (whence
$h^{-1}b^{-1}h=b^{-1}$):
\[
  c = b(ha)b^{-1}(a^{-1}h^{-1})b^{-1}(ha)b
    = h\big(b a b^{-1} a^{-1} b^{-1} a b\big).
\]
By $aba=bab$, we have $b^{-1}ab=aba^{-1}$, whence
$bab^{-1}a^{-1}(b^{-1}ab)=bab^{-1}a^{-1}(aba^{-1})=b$, giving $c=hb$ in $Q$.
Then $ha=g=cb^{-1}c=(hb)b^{-1}(hb)$ simplifies to $h^2 b$, and cancelling $h$
gives $a=hb=c$.
Because $h$ commutes with $b$, $a=hb$ also commutes with $b$, so $aba=bab$
reduces to $a^2 b=ab^2$, forcing $a=b$, $h=1$, and $c=b$. Conversely, mapping
$a,b,c$ to the generator of $\Z$ kills $r$, $R_V$, and $[y,b]$, so
$Q\cong\langle b\rangle\cong\Z$. Under $a=b=c$, the word $w_j$ maps to $b$, so
$G/\ncl{w_j}_G=\{1\}$.

Thus $L[w_j]$ is simply connected with $1$ vertex, $3$ $1$-cells, and $3$
$2$-cells. Its cellular homology has $H_1(L[w_j];\Z)=0$, $H_q(L[w_j];\Z)=0$ for
$q>2$, and $H_2(L[w_j];\Z)$ free abelian of rank
$\chi(L[w_j])-1=(1-3+3)-1=0$. By the Hurewicz and Whitehead theorems,
$L[w_j]$ is contractible.
\end{proof}

We now construct the admissible $3$-ball $M$ for $L$. For $q\in K$, write
$\tr(q)=q+\bar{q}=2\operatorname{Re}(q)$, so $q^{-1}=\bar{q}=\tr(q)-q$ and
$q^2=\tr(q)q-1$. If $p,q\in K$ satisfy $\tr(p)=\tr(q)=s$, multiplying
$pq+q^{-1}p^{-1}=\tr(pq)$ on the right by $p$ gives
$pqp=\tr(pq)p-q^{-1}=\tr(pq)p+q-s$; subtracting the symmetric identity for
$qpq$ yields
\begin{equation}\label{eq:braid-quat}
  pqp - qpq = (\tr(pq) - 1)(p - q).
\end{equation}

Let $D_0=\{(s,v)\in\R^2 : |s|\le\sqrt{3},\ s^2-2\le v\le 1\}$, oriented by
$\mathrm{d}s\wedge\mathrm{d}v$. For $|s|\le\sqrt{3}$,
$\rho(s)=\sqrt{1-s^2/4}\ge 1/2>0$ is real-analytic. Set
\begin{equation}\label{eq:ab-ball}
  b(s) = \frac{s}{2} + \rho(s)\mathbf{i},\qquad
  A(s,v) = \frac{s^2/4 - v/2}{\rho(s)},
\end{equation}
and with the same formulas for $|s|<2$, $s^2-2\le v\le 2$ (a range
needed also for $c$ below), define for $\beta\in\R/2\pi\Z$
\begin{equation}\label{eq:a-formula}
  a(s,v,\beta) = \frac{s}{2} + A(s,v)\mathbf{i}
  + \sqrt{\rho(s)^2 - A(s,v)^2}\,(\cos\beta\,\mathbf{j} + \sin\beta\,\mathbf{k}).
\end{equation}
Direct algebra gives
\begin{equation}\label{eq:rad-factor}
  \rho(s)^2 - A(s,v)^2 = \frac{(v - s^2 + 2)(2 - v)}{4\rho(s)^2}.
\end{equation}
Introducing $(x_1,x_2)=\sqrt{v-s^2+2}\,(\cos\beta,\sin\beta)$, we have
$v=s^2-2+x_1^2+x_2^2$, so the quotient $M$ of $D_0\times(\R/2\pi\Z)$ collapsing
$\beta$ along the arc $v=s^2-2$ (where $a=b$) is identified with the smooth
closed Euclidean $3$-ball
\begin{equation}\label{eq:M-ball}
  M = \{(s,x_1,x_2)\in\R^3 : s^2 + x_1^2 + x_2^2 \le 3\},
  \qquad \partial M = \{v = 1\}.
\end{equation}
Because $2-v=4-s^2-x_1^2-x_2^2\ge 1$ on $M$, substituting~\eqref{eq:rad-factor}
into~\eqref{eq:a-formula} expresses $a$ and $b$ as real-analytic maps
$M\to K$ satisfying $\tr(a)=\tr(b)=s$ and $\tr(ab)=v$. Orient $M$ by
$\mathrm{d}s\wedge\mathrm{d}x_1\wedge\mathrm{d}x_2$, which equals
$\tfrac{1}{2}\,\mathrm{d}s\wedge\mathrm{d}v\wedge\mathrm{d}\beta$ off the axis
$x_1=x_2=0$.

By~\eqref{eq:braid-quat}, $r=aba(bab)^{-1}=1$ on $\partial M=\{v=1\}$ and also
along $v=s^2-2$. Thus $r(\cdot,\cdot,0)\colon(D_0,\partial D_0)\to(K,1)$
contracts relative to $\partial D_0$ because $\pi_2(K,1)=0$. For
a real angle representative put
$e_\beta=\cos(\beta/2)+\sin(\beta/2)\mathbf{i}\in K$. Conjugation by this
element is well defined modulo $2\pi$ since the sign cancels. Thus
$\Ad(e_\beta)$ fixes $\mathbf{i}$ and rotates the $(\mathbf{j},\mathbf{k})$-plane
by $\beta$, so $r(s,v,\beta)=\Ad(e_\beta)(r(s,v,0))$. Applying $\Ad(e_\beta)$
to a relative nullhomotopy on $D_0$ (which remains equal to $1$ along the
collapsed axis $v=s^2-2$ for all homotopy times) gives a continuous
nullhomotopy of $r\colon(M,\partial M)\to(K,1)$.

To define $c(s)$ for $L$, observe that
\begin{equation}\label{eq:fu-52}
  f(u) = u + 2 - \frac{1}{u(u-1)}, \qquad 1 < u < 2,
\end{equation}
has $f'(u)=1+\frac{2u-1}{u^2(u-1)^2}>1$, $\lim_{u\to 1^+}f(u)=-\infty$, and
$\lim_{u\to 2^-}f(u)=7/2>3$. Hence each $s\in[-\sqrt{3},\sqrt{3}]$ determines a
unique real-analytic $u=u(s)\in(1,2)$ with $f(u(s))=s^2$. Setting
$v_c=s^2-u(s)$ in~\eqref{eq:a-formula} at $\beta=0$ defines a real-analytic map
$c(s)=a(s,s^2-u(s),0)\colon M\to K$ (since $v_c-s^2+2=2-u>0$ and
$2-v_c=\frac{1}{u(u-1)}>0$) satisfying $\tr(c)=s$ and
$\tr(cb^{-1})=s^2-\tr(cb)=u$; in particular $b(s)$ and $c(s)$ never commute on
$M$. For any $b,c\in K$ with $\tr(b)=\tr(c)=s$ and $\tr(cb^{-1})=u$, using
$b^2=sb-1$, $c^2=sc-1$, and $u=cb^{-1}+bc^{-1}=c(s-b)+b(s-c)=s(b+c)-cb-bc$
(so $cb=s(b+c)-u-bc$), repeated reduction in
$\operatorname{span}_\R(1,b,c,bc)$ gives
\begin{align}
  V &= u - s(u-1)(b+c) + (u^2-1)bc, \label{eq:V-quat}\\
  cV - Vb &= \big(1 + 2u - u^2 - u^3 + s^2 u(u-1)\big)(c - b). \label{eq:cV-Vb}
\end{align}
Since $s^2=f(u)$ makes the scalar factor in~\eqref{eq:cV-Vb} vanish
identically, $R_V=1$ on all of $M$. Moreover $|s|\le\sqrt{3}<2$ implies
$a,b,c\neq 1$ everywhere on $M$. Taking $([b])$ as the fixed basis of
$G_{\ab}\cong\Z$, Lemma~\ref{lem:degree}(1) applies to $M$.

\begin{lemma}\label{lem:w0-degree}
On the $3$-ball $M$, $\nu_M(w_0)=-1$ and $I_M(w_0)=-1$.
\end{lemma}

\begin{proof}
Put $q=b^{-1}c$, so $\tr(q)=u$ and $q^2=uq-1$. Because
$q^{-2}=c^{-1}bc^{-1}b$, we have $w_0=yb=aq^{-2}$, so $w_0=1$ if and only if
$a=q^2$. Comparing $\tr(a)=s$ and $\tr(ab)=v$ with $\tr(q^2)=u^2-2$ and
$\tr(q^2 b)=u\tr(qb)-\tr(b)=s(u-1)$ (since $qb=b^{-1}cb$ has trace $s$) gives
\begin{equation}\label{eq:w0-traces}
  s = u(s)^2 - 2, \qquad v = s\big(u(s) - 1\big).
\end{equation}
On $[-\sqrt{3},0]$, as $s$ increases, $s^2$ strictly decreases, so $u(s)$
strictly decreases and $s+2-u(s)^2$ strictly increases. At $s=-\sqrt{3}$,
$u(-\sqrt{3})>1$ gives $-\sqrt{3}+2-u(-\sqrt{3})^2<1-\sqrt{3}<0$; at $s=0$,
$f(\sqrt{2})=1+\frac{\sqrt{2}}{2}>0=f(u(0))$ gives $u(0)<\sqrt{2}$, so
$2-u(0)^2>0$. Thus~\eqref{eq:w0-traces} has a unique root $s_0\in(-\sqrt{3},0)$.
Because $1<u(s_0)<\sqrt{2}$, we have $-1<s_0=u(s_0)^2-2<0$ and
$s_0^2-2<-1<v_0=s_0(u(s_0)-1)<0<1$, placing $(s_0,v_0)$ strictly in
$\operatorname{int}(D_0)$. For $s\in[0,\sqrt{3}]$, any solution would satisfy
$\sqrt{2}\le u\le u(\sqrt{3})<\frac{19}{10}$ (since
$f(\frac{19}{10})=\frac{39}{10}-\frac{100}{171}>3$) and
$h(u)=(u^2-2)^2-f(u)=0$. However,
$h''(u)=12u^2-8+\frac{2}{(u-1)^3}-\frac{2}{u^3}>0$ on $[\sqrt{2},\frac{19}{10}]$
with $h(\sqrt{2})=-f(\sqrt{2})<0$ and
$h(\frac{19}{10})=(\frac{161}{100})^2-f(\frac{19}{10})<3-3=0$, so no root
exists for $s\ge 0$. Because $\tr(p)$ and $\tr(pb)$ determine the $1$- and
$\mathbf{i}$-components of $p\in K$ while $s_0^2-2<v_0<1$ forces $q(s_0)^2$ off
$\operatorname{span}_\R(1,\mathbf{i})$, there is a unique angle $\beta_0$ with
$a(s_0,v_0,\beta_0)=q(s_0)^2$.

To determine the local sign at $m_0=(s_0,v_0,\beta_0)$, set
$p_0=a(m_0)=q(s_0)^2$. Differentiating $W_0(m)=a(m)q(s(m))^{-2}$ at $m_0$ gives
$dW_0|_{m_0}=d(R_{p_0^{-1}})_{p_0}(da_{m_0}-d(q^2)_{m_0})$, where right
translation $R_{p_0^{-1}}$ on the connected group $K$ is orientation-preserving.
Write $p=p_{\mathrm{re}}+p_{\mathbf{i}}\mathbf{i}+r_\perp(\cos\theta\,\mathbf{j}+\sin\theta\,\mathbf{k})$
for $p\in K\setminus\operatorname{span}_\R(1,\mathbf{i})$ ($r_\perp>0$). At
$p=\mathbf{j}$, the left-translated tangent frame
$(L_{\mathbf{j}}\mathbf{i},L_{\mathbf{j}}\mathbf{j},L_{\mathbf{j}}\mathbf{k})=(-\mathbf{k},-1,\mathbf{i})$
evaluates under $(\mathrm{d}p_{\mathrm{re}},\mathrm{d}p_{\mathbf{i}},\mathrm{d}\theta)$
to a matrix of determinant $+1$, so $(p_{\mathrm{re}},p_{\mathbf{i}},\theta)$
is positively oriented on $K$. The trace chart
$\Psi_s(p)=(\tr(p),\tr(pb(s)),\theta)=(2p_{\mathrm{re}},s p_{\mathrm{re}}-2\rho(s)p_{\mathbf{i}},\theta)$
therefore has Jacobian $-4\rho(s_0)<0$ relative to $K$. Since
$a(m_0)=q(s_0)^2$, the $\partial_s\Psi_s$ terms cancel in
$d(\Psi_s(a)-\Psi_s(q^2))|_{m_0}=(d\Psi_{s_0})_{p_0}(da_{m_0}-d(q^2)_{m_0})$.
In coordinates $(s,v,\beta)$,
$\Psi_s(a)-\Psi_s(q^2)=(s-u(s)^2+2,\ v-s(u(s)-1),\ \beta-\theta(q(s)^2))$ is
lower-triangular with determinant $1-2u(s_0)u'(s_0)>0$ (as $s_0<0$ and
$f'(u(s_0))>0$ imply $u'(s_0)=2s_0/f'(u(s_0))<0$). Combining the positive
domain Jacobian with $-4\rho(s_0)<0$ yields $\nu_M(w_0)=-1$. Since $[w_0]=[b]$
in $G_{\ab}$, $\det E(w_0)=+1$ and $I_M(w_0)=-1$.
\end{proof}

\begin{lemma}\label{lem:increment}
For every $j\in\Z$, $\nu_M(w_j)=\nu_M(w_0)-2j=-1-2j$.
\end{lemma}

\begin{proof}
Write $b(s)=e^{\mathbf{i}\psi(s)}$ with $\psi(s)=\arccos(s/2)$, which decreases
strictly from $5\pi/6$ at $s=-\sqrt{3}$ to $\pi/6$ at $s=\sqrt{3}$. Define
$Z(s)=-b(s)^{-6}=e^{\mathbf{i}(\pi-6\psi(s))}$ on $M$. On $\partial M=\{v=1\}$,
$\tr(ab)=1$ implies $(ab)^2=ab-1$ and $D=(ab)^3=-1$, so $z=Db^{-6}=Z(s)$ on
$\partial M$. Moreover, $yb$ never enters the circle
$U(1)_{\mathbf{i}}=\operatorname{span}_\R(1,\mathbf{i})\cap K$ on $\partial M$:
if $yb\in U(1)_{\mathbf{i}}$ at $\tau\in\partial M$, then $y$ commutes with
$b(s)\in U(1)_{\mathbf{i}}$, so the honest boundary representation
$\rho_\tau\colon G\to K$ kills $[y,b]$ and factors through
$G/\ncl{[y,b]}_G\cong\Z$ by Lemma~\ref{lem:killers}, contradicting
$b(s)c(s)\neq c(s)b(s)$. Consequently, the homotopy
$t\mapsto yb\,e^{\mathbf{i}tj(\pi-6\psi(s))}$ ($0\le t\le 1$) from $w_0=yb$ to
$ybZ^j$ avoids $1$ on $\partial M$, giving $\nu_M(ybZ^j)=\nu_M(w_0)=-1$.

Because $w_j=ybz^j$ and $ybZ^j$ coincide on $\partial M$, their local-degree
difference equals the global degree on the closed double
$N=M\cup_{\partial M}(-M)\cong S^3$ of the glued map
$(ybz^j)\cup(ybZ^j)=\mu\circ((yb\cup yb),\ (z\cup Z)^j)$, where
$\mu\colon K\times K\to K$ is multiplication. Since the fundamental class in
$H^3(K;\Z)$ is primitive under $\mu$, degree on $N\to K$ is additive under
pointwise multiplication. The folded map $yb\cup yb$ factors through $M$ and
has degree $0$; likewise $Z^{-1}\cup Z^{-1}$ has degree $0$. Hence
\[
  \nu_M(w_j) - \nu_M(ybZ^j) = \deg\big((z\cup Z)^j\big)
  = j\deg(z\cup Z) = j\deg\big((zZ^{-1})\cup 1\big).
\]
Set $F=zZ^{-1}\colon(M,\partial M)\to(K,1)$. Under $\Ad(e_\beta)$, $b(s)$ and
$Z(s)$ are fixed, so $F(s,v,\beta)=\Ad(e_\beta)(F(s,v,0))$. Write
$F(s,v,0)=w_\Delta(s,v)+r_\perp(s,v)(\cos\theta_0\,\mathbf{j}+\sin\theta_0\,\mathbf{k})$
where $w_\Delta(s,v)=p_{\mathrm{re}}+ip_{\mathbf{i}}$ maps $D_0$ to the closed
unit complex disc $\Delta=\{|\zeta|\le 1\}$ (oriented by
$\mathrm{d}p_{\mathrm{re}}\wedge\mathrm{d}p_{\mathbf{i}}$). Both boundary arcs
of $\partial D_0$ map into $\partial\Delta=S^1$: on $v=1$, $F=1$, while on
$v=s^2-2$ we have $a=b$, $z=b^6 b^{-6}=1$, and
$w_\Delta(s,s^2-2)=Z(s)^{-1}=-e^{6i\psi(s)}=e^{i(\pi+6\psi(s))}$. Over any
regular value $\zeta_*=p_{\mathrm{re}}^*+ip_{\mathbf{i}}^*\in\operatorname{int}(\Delta)$
of $w_\Delta$, choose $q_*=p_{\mathrm{re}}^*+p_{\mathbf{i}}^*\mathbf{i}+\sqrt{1-|\zeta_*|^2}\,\mathbf{j}\in K\setminus U(1)_{\mathbf{i}}$.
Because $q_*\neq 1$, $(F\cup 1)^{-1}(q_*)$ lies in $\operatorname{int}(M)$ off
the axis and corresponds bijectively to $w_\Delta^{-1}(\zeta_*)$ with
$\partial_\beta\theta=+1$; since
$(p_{\mathrm{re}},p_{\mathbf{i}},\theta)$ is positively oriented on $K$,
$\deg(F\cup 1)=\deg(w_\Delta\colon(D_0,\partial D_0)\to(\Delta,\partial\Delta))$.
With the counterclockwise boundary orientation of
$\mathrm{d}s\wedge\mathrm{d}v$, $s$ increases from $-\sqrt{3}$ to $\sqrt{3}$
along the lower arc $v=s^2-2$ (where $\pi+6\psi(s)$ decreases from $6\pi$ to
$2\pi$) and $w_\Delta\equiv 1$ along the upper arc $v=1$, giving winding number
$(2\pi-6\pi)/(2\pi)=-2$. Thus $\deg(F\cup 1)=-2$ and $\nu_M(w_j)=-1-2j$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Normal generation and contractibility of $L[w_j]$ are proved in
Lemma~\ref{lem:killers}, and the four-step relative $4$-deformation between
$L[w_i]$ and $L[w_j]$ is given by Proposition~\ref{prop:four-deform}. In
$G_{\ab}\cong\Z$ generated by $[b]$, every $w_j$ has image $+[b]$, so
$\det E(w_j)=+1$; Lemmas~\ref{lem:degree}(4), \ref{lem:w0-degree}, and
\ref{lem:increment} give $I_M(w_j,\T)=I_M(\varphi(w_j,\T))=-1-2j$, establishing
\eqref{eq:main-values} and~\eqref{eq:main-sep}. Because $b(s)$ never equals $1$
on $M$ (and $a=(ba)b(ba)^{-1}$, $c=VbV^{-1}$ are conjugate to $b$ in $G$),
Lemma~\ref{lem:degree}(5) excludes any tuple containing a conjugate of
$b^{\pm 1}$, $a^{\pm 1}$, or $c^{\pm 1}$. Finally, any $3$-deformation from
$L[w_i]$ to $L[w_j]$ relative to $L$ would produce $k\ge 0$ and
$\varphi\in\Aut(G*F_k)$ over $G$ with $(w_i,\T)\AC\varphi(w_j,\T)$ in $G*F_k$
by~\cite[Lemma~2.1]{SC2026}, contradicting~\eqref{eq:main-sep} when $i\neq j$.
\end{proof}

\section{Separating the two meridians in split link groups}\label{sec:split}

Separating the shared meridian $b$ of $3_1$ and $5_2$ into two distinct
generators $b$ and $d$ transfers the all-integer invariant from weight one to
minimal normal rank $k+2$. The sphere separating the components
gives the free product of their groups by van Kampen. The extra $k$
free factors can be realized by split unknots.

\begin{proposition}\label{prop:split}
Let $H=\langle a,b\mid r\rangle * \langle c,d\mid R_V(c,d)\rangle$, where
$R_V(c,d)$ replaces $b$ by $d$ throughout $R_V$. For every $k\ge 0$, the free
product $H*F_k$ has weight $w(H*F_k)=k+2$, and the normally generating
$(k+2)$-tuples
\begin{equation}\label{eq:split-tuples}
  T_j = (w_j,\ bd^{-1},\ \T) \in (H*F_k)^{k+2} \qquad (j\in\Z),
\end{equation}
with $w_j$ spelled in $a,b,c$ as in~\eqref{eq:wj-def}, have identical images in
$(H*F_k)_{\ab}\cong\Z^{k+2}$ yet lie in pairwise distinct Andrews--Curtis
classes in $H*F_k$. They remain pairwise separated under further stabilization
and under arbitrary automorphisms of $H*F_k$ over $H$.
\end{proposition}

\begin{proof}
Killing $bd^{-1}$ projects $H$ onto $G=\pi_1(L)$, where $w_j$ normally
generates by Lemma~\ref{lem:killers}; hence each $T_j$ normally generates
$H*F_k$. Since $(H*F_k)_{\ab}\cong\Z^{k+2}$ with meridian-and-spare basis
$([b],[d],[t_1],\dots,[t_k])$, we have $w(H*F_k)\ge k+2$, so $w(H*F_k)=k+2$.
In this basis, $[a]=[b]$ and $[c]=[d]$, so for every $j\in\Z$ the first two
rows of $E(T_j)$ are $(3,-2,0,\dots,0)$ and $(1,-1,0,\dots,0)$, with
$\det E(T_j)=-1$ independent of $j$.

To build a $6$-dimensional admissible family ($r=2$), form the quotient $C$ of
$[-\sqrt{7/2},\sqrt{7/2}]\times\SO$ by identifying $(s',R)\sim(s',R')$ at each
endpoint $s'=\pm\sqrt{7/2}$ whenever $R(\mathbf{i})=R'(\mathbf{i})$. Near each
end $s'=\pm(\sqrt{7/2}-r_\pm^2)$, $C$ is glued smoothly as the associated
$2$-disc bundle $\SO\times_{S^1}D^2$ of the projection
$\SO\to S^2$, $R\mapsto R(\mathbf{i})$, with $S^1=\{R_\alpha : R_\alpha(\mathbf{i})=\mathbf{i}\}$
acting by $R_\alpha(\mathbf{j})=\cos\alpha\,\mathbf{j}+\sin\alpha\,\mathbf{k}$;
because $\mathrm{d}s'=\mp 2r_\pm\,\mathrm{d}r_\pm$, the product orientation on
$(-\sqrt{7/2},\sqrt{7/2})\times\SO$ extends smoothly across both $S^2$ ends,
making $C$ a smooth closed oriented $4$-manifold. Extending $u(s')=f^{-1}((s')^2)$
to $u(\pm\sqrt{7/2})=2$ (where $f'(2)=7/4\neq 0$, so $2-u(s')$ vanishes to
first order in $\sqrt{7/2}-|s'|=r_\pm^2$), the rotated pair
$(c,d)=(R(c(s')),R(b(s')))$ is smooth across both ends (where $c=d$), satisfies
$R_V(c,d)=1$ everywhere on $C$, and satisfies $|\tr(c)|=|\tr(d)|=|s'|\le\sqrt{7/2}<2$,
so $c,d\neq 1$.

Take $M_H=D_0\times C$ (note that the corners of $\partial D_0$ at
$(\pm\sqrt{3},1)$ can either be smoothed or retained topologically, as
Lemma~\ref{lem:degree}(2) uses only singular cohomology of the double). Evaluate
$(a,b)$ on $D_0$ by $(a(s,v,0),b(s))$ and $(c,d)$ on $C$. On
$\partial M_H=(\partial D_0)\times C$, both $r=1$ and $R_V(c,d)=1$ hold, while
$a,b,c,d$ all miss $1\in K$ throughout $M_H$ and are therefore nullhomotopic on
$M_H$. Thus Lemma~\ref{lem:degree}(2)--(4) applies.

Consider the word lift $(w_j,bd^{-1})\colon M_H\to K^2$. A point
$((s,v),s',R)\in M_H$ satisfies $b(s)d(s',R)^{-1}=1$ if and only if
$s'=s\in[-\sqrt{3},\sqrt{3}]\subset(-\sqrt{7/2},\sqrt{7/2})$ and
$R=R_\alpha\in S^1$. Varying $s'$ and the image of the axis
$R(\mathbf{i})$ moves $d$ by a submersion. Thus $bd^{-1}=1$ is a
transverse slice $\Sigma\cong D_0\times S^1$. Put $\beta=-\alpha$.
On this slice the first component is
\[
 R_{-\beta}\big(w_j(a(s,v,\beta),b(s),c(s))\big)
\]
where rotations act on imaginary parts. This circle action is
single-valued without choosing a global half-angle lift.

Over $\partial D_0$, including the arc $v=s^2-2$, the glued assignment
is a nontrivial representation of $G$, so $w_j$ cannot be $1$ there.
Choose a compact smooth domain $U_0\subset\operatorname{int}(D_0)$
containing the projection of all common zeros in its interior.
Over $U_0\times S^1$ use $y=bd^{-1}$ as normal coordinates. Indeed
its differential identifies each normal space with $T_1 K$,
so tubular projection together with $y$ gives product coordinates
on a sufficiently small tube by the inverse function theorem and
compactness. Compare the product orientation in the order
$(s,v,\beta,y)$ with that on $M_H$. This gives a single sign
$\varepsilon$ on the connected interior of the slice, including the
reversal of the angle and independent of $j$.

Excise the zero-free complement. In a chart ball about $1$ contract
the $y$ argument of the first component to $1$, leaving the second
component equal to $y$. The outer normal boundary has $y\ne1$ and on
the other boundary the first component avoids $1$ at $y=1$.
We now have a product with the identity. The circle action preserves
degree by the argument of Lemma~\ref{lem:degree}. The excised part of
the original ball contributes zero as well. Thus Theorem~\ref{thm:main}
gives $\nu_{M_H}(T_j)=\varepsilon(-1-2j)$ and
$I_{M_H}(\varphi(T_j))=-\varepsilon(-1-2j)$, distinct for all $j\in\Z$.
\end{proof}

\begin{remark}\label{rem:blm-split}
Proposition~\ref{prop:split} furnishes infinitely many Andrews--Curtis classes
with one abelianization class at minimal weight in the split link groups
$\pi_1(S^3\setminus(3_1\sqcup 5_2))*F_k$, extending the failure of the
Borovik--Lubotzky--Myasnikov property~\cite{BLM2005}. Note that one cannot
deduce Proposition~\ref{prop:split} merely by quotienting $H$ by $bd^{-1}$:
killing $bd^{-1}$ turns the second entry of $T_j$ into the identity $1$, and as
recalled in Section~\ref{sec:boundaries}, adjoining an identity row collapses
all killers into a single class.
\end{remark}

\section{Presentations with two fixed relators and rank-three identifications}\label{sec:frozen}

For a two-bridge word $W$ in $b,c$, write $L_W=\langle a,b,c\mid r,R_W\rangle$
and $G_W=\pi_1(L_W)$. Before stating the two-fixed-relator theorem, we record
the one-spare coordinate exchange used to convert rank-two paths allowing
Nielsen basis changes into pure fixed-basis elementary streams in $F(x,y,z)$.

\begin{lemma}\label{lem:one-spare-exchange}
Let $Q=(q_0(x,y),q_1(x,y))$ normally generate $F(x,y)$, equipped with explicit
factorizations of $x$ and $y$ as products of conjugates of $q_0^{\pm 1}$ and
$q_1^{\pm 1}$. Then for every $\psi\in\Aut(F(x,y))$,
$(q_0(x,y),q_1(x,y),z)\AC(\psi(q_0),\psi(q_1),z)$ in $F(x,y,z)$ by explicit
elementary moves (inversions, conjugations, and right multiplications) on the
fixed generator set $\{x,y,z\}$.
\end{lemma}

\begin{proof}
By Nielsen's theorem it suffices to realize the single-coordinate exchanges and
shears $(x,y)\mapsto(x^{-1},y)$, $(y,x)$, and $(xy^{\pm 1},y)$ on a template
pair $(q_0(u_0,u_1),q_1(u_0,u_1),t)$ whenever $(u_0,u_1,t)$ is a basis of
$F(x,y,z)$. Evaluating the normal-generation certificate of row~$i$ ($i\in\{0,1\}$)
at $(u_0,u_1)$ expresses $u_i^{-1}$ as a product of conjugates of
$q_0(u_0,u_1)^{\pm 1}$ and $q_1(u_0,u_1)^{\pm 1}$. By
Lemma~\ref{lem:donor-spare}(1), holding slots $0$ and $1$ turns slot~$2$ ($t$)
into $t u_i^{-1}$. Holding slot~$2$ ($t u_i^{-1}$), replacing each occurrence
of $u_i$ in slots $0$ and $1$ by $t$ turns them into $q_0,q_1$ evaluated at
$u_i\leftarrow t$. Evaluating the same certificate at the new pair expresses
$t^{-1}$, so left-multiplying slot~$2$ ($t u_i^{-1}$) by $t^{-1}$ via
Lemma~\ref{lem:donor-spare}(1) and inverting slot~$2$ leaves $u_i$ in slot~$2$
and $t$ in place of $u_i$ inside slots $0$ and $1$. While $u_i$ sits isolated
in slot~$2$, we may invert slot~$2$ ($u_i\mapsto u_i^{-1}$) or right-multiply
slot~$2$ by $u_{1-i}^{\pm 1}$ via the certificate of $u_{1-i}$, and repeating
the exchange puts the modified coordinate back into slots $0,1$ while restoring
$t$ to slot~$2$. Swapping the two coordinates is the composite of
the three exchanges with slot~$2$ in the order $0,1,0$.
\end{proof}

\begin{theorem}\label{thm:frozen}
For each row of Table~\ref{tab:frozen}, the word $k c^{-1}$ normally generates
$G_W=\pi_1(L_W)$, and for every $n\ge 0$ and every $\varphi\in\Aut(G_W*F_n)$
over $G_W$, the stabilized tuple $(k c^{-1},\T)$ in $G_W*F_n$ cannot reach any
tuple containing a conjugate of $b^{\pm 1}$ (nor $\varphi(b,\T)$) by
Andrews--Curtis moves; in particular, $L_W[k c^{-1}]$ admits no $3$-deformation
to $L_W[b]$ relative to $L_W$, although both are contractible and $4$-deformable
relative to $L_W$. Equivalently, in $F(a,b,c,t_1,\dots,t_n)$, no sequence of
Andrews--Curtis moves on $(r,R_W,k c^{-1},\T)$ keeping the first two entries
equal to $(r,R_W)$ throughout can produce a conjugate of $b^{\pm 1}$ in any
remaining slot.

By contrast, when all three entries are allowed to move in $F(a,b,c)$, each
triple $(r,R_W,k c^{-1})$ is ordinarily Andrews--Curtis equivalent on the fixed
generators $(a,b,c)=(x,y,z)$ to $(P,z)$ for the rank-two pair $P$ listed in
Table~\ref{tab:frozen}.
\end{theorem}

\begin{table}[ht]
\centering
\caption{Presentations $\langle a,b,c\mid r,R_W,k c^{-1}\rangle$ in
Theorem~\ref{thm:frozen}, with $(a,b,c)=(x,y,z)$.}\label{tab:frozen}
{\small
\begin{tabular}{@{}llllrr@{}}
\toprule
$W$ & $k$ & Pair $P$ in $F(x,y)$ & Stream & Steps & Products \\
\midrule
$\word{bc}$ & $ab$ & $(x,y)$ & hand & --- & --- \\
$\word{bc}$ & $b^{-2}a^2$ & $P_1=(\word{yXYXyxx},\word{YYxyXyx})$ & \texttt{P1} & $291$ & $67$ \\
$\word{bCBcbCBc}$ & $a^{-1}b$ & $\mathrm{AK}(3)=(\word{xyxYXY},\word{xxxYYYY})$ & \texttt{AK3} & $501$ & $102$ \\
\bottomrule
\end{tabular}}
\end{table}

\begin{proof}
We first verify the unrestricted rank-three equivalences and normal generation.
In the first row ($W=\word{bc}$, $k=ab$), holding $r$ and $abc^{-1}$ fixed and
substituting $c=ab$ into $R_{\word{bc}}=cbcb^{-1}c^{-1}b^{-1}$ by
Lemma~\ref{lem:donor-spare}(1) gives in the second slot, modulo $r$,
\[
 (ab)b(ab)\,[b(ab)b]^{-1}=(ab)^2a(ab)^{-2}=aba^{-1}.
\]
Here $bab=aba$ and $(ab)^3$ is central. Correct the second slot to
this last word using $r$, then conjugate to $b$. With $b$ fixed
reduce $r$ to $a$, then use $a,b$ to obtain $c^{-1}$ in the last
slot and invert it.

For the second and third rows, Subsection~\ref{subsec:cert-normal} of
Appendix~\ref{app:certificates} prints explicit $(5,5)$- and $(7,6)$-factor
normal-generation certificates expressing $x$ and $y$ in $F(x,y)$ from
$P_1=(\word{yXYXyxx},\word{YYxyXyx})$ and
$\mathrm{AK}(3)=(\word{xyxYXY},\word{xxxYYYY})$, respectively. Compiling the
two-slide and three-slide cyclic chains of Subsection~\ref{subsec:cert-chains}
via Lemma~\ref{lem:one-spare-exchange} and substituting $z$ for $k(x,y)$ in the
second relator produces the fixed-basis elementary streams \texttt{P1} ($291$
moves, $67$ products, peak total reduced length $67$, ending at
$(\word{xyxYXY},\word{zyzYZY},\word{YYxxZ})$) and \texttt{AK3} ($501$ moves,
$102$ products, peak total reduced length $67$, ending at
$(\word{xyxYXY},\word{zyZYzyZYzYZyzYZyzY},\word{XyZ})$) printed in full in
Subsection~\ref{subsec:cert-streams}. Direct free reduction verifies both
streams forward and backward, proving $(P,z)\AC(r,R_W,k c^{-1})$ in $F(x,y,z)$
and simultaneously certifying that $k c^{-1}$ kills $G_W$ and $L_W[k c^{-1}]$
is contractible.

Next, for $W=\word{bc}$ (two trefoils), use the $3$-ball $M$ of~\eqref{eq:M-ball}
with $c(s)=a(s,1,0)$, so $\tr(cb)=1$ and $R_{\word{bc}}=1$ on all of $M$ by
\eqref{eq:braid-quat} ($c$ is continuous at $s=\pm\sqrt{3}$, where $c=b$, and
smooth on $M\setminus\{(\pm\sqrt{3},0,0)\}$). Lemma~\ref{lem:degree}(1) applies.
\begin{itemize}
\item For $k=ab$, $abc^{-1}=1$ means $ab=c$, requiring $\tr(ab)=s$ ($v=s$) and
$\tr(ab^2)=s\tr(ab)-\tr(a)=vs-s=1$. Thus $s^2-s-1=0$. Since $v\le 1$, only
$s=(1-\sqrt{5})/2$ is admissible, with $s^2-2=s-1<s=v<1$ strictly interior and
$s^2<3$ placing $c(s)$ off $\operatorname{span}_\R(1,\mathbf{i})$. The Jacobian
of $(v-s,vs-s-1)$ in $(s,v)$ is $1-2s=\sqrt{5}>0$, and $\beta$ enters with
derivative $+1$; since $\Psi_s$ has Jacobian $-4\rho(s)<0$, we obtain
$\nu_M(abc^{-1})=-1$. Here $\det E(abc^{-1})=+1$, so $I_M(abc^{-1})=-1$.
\item For $k=b^{-2}a^2$, put $q=\tr(ab^{-1})=s^2-v$. Using $a^2=sa-1$ and
$b^{-2}=sb^{-1}-1$, the trace conditions $(\tr(k)-s,\tr(kb)-1)=(0,0)$ become
\[
  F_1 = s^2 q - 2s^2 + 2 - s = 0, \qquad F_2 = sq - s - 1 = 0.
\]
Then $F_1-sF_2=2-s^2=0$, giving $s=\pm\sqrt{2}$ and $v=s^2-q=1-1/s$. Only
$s=\sqrt{2}$ satisfies $v\le 1$, with $s^2-2=0<1-1/\sqrt{2}<1$ strictly
interior and $s^2=2<3$. Since $\partial(F_1,F_2)/\partial(s,q)=-2s^2=-4$ at
$sq=s+1$ and $\partial(s,q)/\partial(s,v)=-1$, the $(s,v)$-Jacobian is $+4>0$,
giving $\nu_M(b^{-2}a^2 c^{-1})=-1$. Because $[b^{-2}a^2 c^{-1}]=-[b]$ in
$(G_{\word{bc}})_{\ab}$, $\det E(b^{-2}a^2 c^{-1})=-1$ and
$I_M(b^{-2}a^2 c^{-1})=+1$.
\end{itemize}
In both cases $I_M(k c^{-1},\T)=\pm 1\neq 0$, whereas Lemma~\ref{lem:degree}(5)
gives $I_M=0$ on any tuple containing a conjugate of $b^{\pm 1}$.

Finally, for $W=\word{bCBcbCBc}$ (trefoil and stevedore), put $X=s^2$ and
$u=\tr(cb^{-1})$. Expanding in $\operatorname{span}_\R(1,b,c,bc)$ gives
$cW-Wb=\Phi(X,u)(b-c)$ with
\begin{equation}\label{eq:stev-phi}
  \Phi(X,u) = -(u-1)(u-2)X^2 + (2u^3 - 2u^2 - 5u + 4)X - (u+1)(u^3 - 3u + 1).
\end{equation}
Viewed as a polynomial in $X$, $\Phi$ has discriminant
$\Delta(u)=5u^2-12u+8=5(u-6/5)^2+4/5>0$ for all $u\in\R$, so $\Phi_X$ never
vanishes on $\{\Phi=0\}$. At $X=0$, $\Phi(0,u)=-(u+1)(u^3-3u+1)$ has four
simple roots in $(-1.88,-1.87)$, at $-1$, in $(0.34,0.35)$, and in
$(1.53,1.54)$; testing $\Phi_X(0,u)=2u^3-2u^2-5u+4$ shows signs $-,+,+,-$ at
these four roots. Let $l\in(-1.88,-1.87)$ and $h\in(1.53,1.54)$ be the outer
roots of $u^3-3u+1=0$. By the implicit function theorem (including across
$u=1$, where $\Phi(X,1)=-X+2$ gives $X(1)=2$ and $\Phi_X(2,1)=-1<0$), there is
a unique real-analytic branch $X(u)$ on $[l,h]$ with $\Phi(X(u),u)=0$ and
$\Phi_X(X(u),u)=-\sqrt{\Delta(u)}<0$. Since $X(l)=X(h)=0$ with $X'(l)>0$,
$X'(h)<0$, and $X(1)=2>0$, we have $X(u)>0$ on $(l,h)$, and the double cover
$\mathcal{C}=\{(s,u) : u\in[l,h],\ s^2=X(u)\}$ is a smooth circle. Because
$\Phi(u+2,u)=-1\neq 0$ and, with $t=u-1$,
$-\Phi(3,u)=(t^2-t/2)^2+\frac{11}{4}(t-2/11)^2+\frac{10}{11}>0$, continuity from
$u=1$ ($X(1)=2<3$) forces $0\le s^2<u+2$ and $s^2<3$ everywhere on $\mathcal{C}$.

Fiberwise over $\theta=(s,u)\in\mathcal{C}$, let $(v,\beta)$ run over
$s^2-2\le v\le 1$ with $\beta$ collapsed at $v=s^2-2$. This produces a smooth
oriented solid torus $M_{\mathrm{st}}\cong S^1\times D^2$ on which $b,c$ (with
$\tr(cb)=s^2-u$ at angle $0$) never commute, $R_W=1$ identically, and $a,b,c\neq 1$.
At $\beta=0$, $r$ maps the annulus $\{(\theta,v) : s^2-2\le v\le 1\}$ to $K$
taking both boundary circles to $1$; since $\pi_1(K)=\pi_2(K)=0$, this map
contracts relative to both boundary circles, and rotating by $\Ad(e_\beta)$
contracts $r\colon(M_{\mathrm{st}},\partial M_{\mathrm{st}})\to(K,1)$.

For $k=a^{-1}b$, $a^{-1}bc^{-1}=1$ means $c=a^{-1}b$, requiring
$u=\tr(cb^{-1})=\tr(a^{-1})=s$ and $\tr(c)=\tr(a^{-1}b)=s^2-v=s$, so
$v=s^2-s$. Along $u=s$,
\begin{equation}\label{eq:stev-sextic}
  p(s) = -\Phi(s^2,s) = s^6 - 5s^5 + 5s^4 + 6s^3 - 7s^2 - 2s + 1
\end{equation}
changes sign on the six disjoint intervals $(-0.95,-0.94)$, $(-0.50,-0.49)$,
$(0.29,0.30)$, $(1.24,1.25)$, $(2.13,2.14)$, and $(2.77,2.78)$, isolating all
six roots as simple real roots. The last two satisfy $u=s>2.13>h$, and on the
first four $\Phi_X(s^2,s)$ has signs $-,+,+,-$. Thus only the first root
$s_1\in(-0.95,-0.94)$ and the fourth root $s_4\in(1.24,1.25)$ lie on
$\mathcal{C}$. At $s_1$, $v=s_1^2-s_1>1$ lies outside $M_{\mathrm{st}}$; at
$s_4$, $s_4^2-2<s_4^2-s_4<0.32<1$ lies strictly inside $M_{\mathrm{st}}$. Since
$-p'(s_4)=2s_4\Phi_X(s_4^2,s_4)(1-s'(s_4))\neq 0$, $u-s$ vanishes transversely
along $\mathcal{C}$ at $s_4$, while $\partial_v(s^2-v-s)=-1$ and the transverse
angle $\beta$ enters with derivative $+1$. Thus $a^{-1}bc^{-1}$ has a single
nondegenerate interior zero on $M_{\mathrm{st}}$, giving
$|I_{M_{\mathrm{st}}}(a^{-1}bc^{-1},\T)|=1\neq 0$.

All these degrees are nonzero, whereas $b$ avoids $1$ throughout
each family. Lemma~\ref{lem:degree} gives the endpoint exclusion at
every stabilization. The relation $R_W$ makes $b$ conjugate to $c$,
and $r$ makes it conjugate to $a$. Thus $b$ also normally generates
$G_W$. Both fillings are simply connected of Euler characteristic
one, hence contractible by the argument of Lemma~\ref{lem:killers}.
Use Proposition~\ref{prop:four-deform} for dimension four and
\cite[Lemma~2.1]{SC2026} for the obstruction in dimension three.

Projecting a path fixing the literal entries $(r,R_W)$ to $G_W*F_n$
makes products by those donors idle. Conversely, lift each move of
a quotient path to the free group, choosing any word lifts of the
conjugators and retaining both donors. A prescribed final lift of
any entry differs only by a factor in $\ncl{r,R_W}$, which
Lemma~\ref{lem:donor-spare}(1) corrects with both donors fixed.
This proves the endpoint equivalence.
\end{proof}

\begin{remark}
Over\label{rem:p1-target} the two-trefoil base $L_{\word{bc}}$, consider instead $k=ab^{-1}$, i.e.\
last row $ab^{-1}c^{-1}$. Substituting $c=ab^{-1}$ into
$R_{\word{bc}}$ gives $a^2(bab)^{-1}=ab^{-1}a^{-1}$ modulo $r$.
Correct the row with the two donors, conjugate and invert to obtain
$b$, then isolate $a$ and $c$ as above. This gives an ordinary path
to $(a,b,c)$. On the $3$-ball $M$, $ab^{-1}=c$ reduces to $(s^2-v-s,s-1)=(0,0)$,
with unique interior root $(s,v)=(1,0)$, $(s,v)$-Jacobian $+1>0$,
$\nu_M(ab^{-1}c^{-1})=-1$, $\det E(ab^{-1}c^{-1})=-1$, and
$I_M(ab^{-1}c^{-1})=+1$. Thus our signed degree separates $P_1$'s row
$b^{-2}a^2 c^{-1}$ ($I_M=+1$) from $b$ ($I_M=0$) and from $abc^{-1}$
($I_M=-1$), but agrees with $ab^{-1}c^{-1}$ ($I_M=+1$). If
$(b^{-2}a^2 c^{-1},\T)\AC(ab^{-1}c^{-1},\T)$ held in $G_{\word{bc}}*F_n$ for
some $n\ge 0$, lifting with $(r,R_{\word{bc}})$ retained would yield a stable
Andrews--Curtis trivialization of $P_1$; whether such a relative path exists
remains open. Notice also that replacing the seven-letter first word $\word{yXYXyxx}$ of
$P_1$ by the six-letter word $\word{yXYxyx}$ yields another determinant~$-1$
pair $(\word{yXYxyx},\word{YYxyXyx})$ with exponent matrix
$\bigl(\begin{smallmatrix}1&1\\1&0\end{smallmatrix}\bigr)$, which reduces
ordinarily to $(x,y)$ in the $13$ signed steps of stream \texttt{SHORT13} in
Subsection~\ref{subsec:cert-controls}; that stream fails on $P_1$.
\end{remark}

\section{Vanishing of the degree comparison on double-twist fillings and the braid group}\label{sec:vanishing}

Here the comparison with the meridian always gives zero under a
lift-independence hypothesis. For $m>0$ the second knot group has
the presentation of $J(3,-2m)$ in~\cite[\S3.2.1]{Tran2016}, after
naming the meridians $b,c$. For $m=-n<0$ the word of
\cite[\S3.1.1]{Tran2016} for $J(3,2n)$ is
$\word{bC}(\word{BcBCbC})^{n-1}\word{Bc}=cV^{-n}b$ by free reduction.
The relation $Wb=cW$ is unchanged by adding these outer letters.
For $m=0$ the relation is $c=b$.
Consider $L_{V^m}=\langle a,b,c\mid r,R_{V^m}\rangle$ with
last row $abc^{-1}$. Substituting $c=ab$ into $V=\word{bCbcBc}$ yields
$a^{-1}ba^2 b$; since $D=(ab)^3=(aba)(bab)=a(ba^2 b)a$ is central modulo $r$,
we have $ba^2 b=Da^{-2}$ and $V(b,ab)=Da^{-3}$ modulo $r$. Putting $n=3m$,
$cV^m=V^m b$ at $c=ab$ becomes $ab a^{-n}=a^{-n}b$; conjugating successively by
$a^n$, $b^{-1}$, and $a^{-1}$ and using $b^{-1}ab=aba^{-1}$ transforms
$R_{V^m}(ab,b)$ into $b^{n+1}a^{-n}$. In the quotient by $r$
and this new row, $a^n=b^{n+1}$ is central since it commutes with
both generators. Conjugacy gives $b^n=b^{n+1}$, hence $a=b=1$.
Lemma~\ref{lem:donor-spare}(1) now gives $c^{-1}$ in the third slot.
Inverting it yields $(r,b^{3m+1}a^{-3m},c)$ in $F(a,b,c)$.
For $m\ge1$ inverting the power row recovers $\mathrm{AK}(3m)$.
For $m\le-1$ exchange $a,b$, invert the braid row and cyclically rotate
the power row to recover $\mathrm{AK}(3|m|-1)$ up to row inversion.

\begin{proposition}\label{prop:zero}
Let $m\in\Z$ and let $M$ be any compact oriented $3$-manifold with continuous
generator maps $a,b,c\colon M\to K$ defining nontrivial homomorphisms
$\pi_1(L_{V^m})\to K$ on $\partial M$. If the local degree $\deg_1$ over
$1\in K$ of the meridian $b\in\pi_1(L_{V^m})$ is independent of word lifts in
$F(a,b,c)$, then $\deg_1(abc^{-1})=\deg_1(b)$ on $(M,\partial M)$, and the same
equality holds on $M\times K^k$ after appending $k$ spare coordinate
projections. Likewise, on any compact oriented $3$-manifold $M$ of assignments
for $B_3=\langle a,b\mid r\rangle$ with nontrivial boundary representations and
lift-independent degree on $b$, every killer $w\in F(a,b)$ of $B_3$ satisfies
$\deg_1(w)=e(w)\deg_1(b)$, where $e(w)\in\{\pm 1\}$ is the total exponent sum
of $w$.
\end{proposition}

\begin{proof}
Let $\rho=(f_1,\dots,f_d)\colon M\to K^d$ be the generator assignment ($d=3$ or
$d=2$), and let $w\in F(x_1,\dots,x_d)$ have exponent vector $(e_1,\dots,e_d)$.
Assume $\rho(\partial M)$ lies in the avoidance space
\[
  \mathcal{A}_w = \{q=(q_1,\dots,q_d)\in K^d : q_1\neq 1,\dots,q_d\neq 1,\ w(q)\neq 1\}.
\]
Let $\eta\in H^3(K,K\setminus\{1\};\Z)\cong\Z$ be the local orientation class,
whose restriction $\omega_1\in H^3(K;\Z)$ is primitive under multiplication on
$K$. On the pair $(K^d,\mathcal{A}_w)$, the evaluation maps $\mathrm{ev}_w$ and
$\mathrm{ev}_{x_i}$ define
\[
  \Theta_w = \mathrm{ev}_w^*(\eta) - \sum_{i=1}^d e_i\,\mathrm{ev}_{x_i}^*(\eta)
  \in H^3(K^d,\mathcal{A}_w;\Z).
\]
By primitivity of $\omega_1$, $\Theta_w$ restricts to $0$ in $H^3(K^d;\Z)$, so
in the exact sequence of $(K^d,\mathcal{A}_w)$ we have $\Theta_w=\delta(\alpha)$
for a class $\alpha\in H^2(\mathcal{A}_w;\Z)$. Pairing with $[M,\partial M]$
yields
\begin{equation}\label{eq:theta-bdry}
  \deg_1(w(\rho)) - \sum_{i=1}^d e_i\deg_1(f_i)
  = \langle \rho^*(\delta\alpha), [M,\partial M]\rangle
  = \langle \alpha, (\rho|_{\partial M})_*[\partial M]\rangle.
\end{equation}
Whenever $\rho|_{\partial M}\colon\partial M\to\mathcal{A}_w$ is homotopic
inside $\mathcal{A}_w$ into a subspace $Y\subseteq\mathcal{A}_w$ for which
$H_2(Y;\Z)$ is a torsion group, $(\rho|_{\partial M})_*[\partial M]$ is a
torsion class in $H_2(\mathcal{A}_w;\Z)$; since $\langle\alpha,\cdot\rangle$
takes values in $\Z$, the right-hand side of~\eqref{eq:theta-bdry} vanishes.

For $B_3$, every nontrivial representation $(a,b)\in\mathcal{R}_{\mathrm{br}}$
satisfies $a\neq 1$, $b\neq 1$ (since $a$ and $b$ are conjugate in $B_3$), and
$w(a,b)\neq 1$ for every killer $w$, so $\mathcal{R}_{\mathrm{br}}\subseteq\mathcal{A}_w$.
The diagonal $\Delta_{\mathrm{diag}}=\{(b,b) : b\neq 1\}\cong K\setminus\{1\}\cong\R^3$
is contractible. Off $\Delta_{\mathrm{diag}}$, \eqref{eq:braid-quat} forces
$\tr(ab)=1$ and $|s|<\sqrt{3}$ for $s=\tr(a)=\tr(b)$, parametrizing each pair
uniquely as $(R(a(s,1,0)),R(b(s)))$ with $(s,R)\in(-\sqrt{3},\sqrt{3})\times\SO$.
As $s\to\pm\sqrt{3}$, $a(s,1,0)\to b(\pm\sqrt{3})$, exhibiting
$\mathcal{R}_{\mathrm{br}}$ as the adjunction space
$\Delta_{\mathrm{diag}}\cup_f([-\sqrt{3},\sqrt{3}]\times\SO)$ attached along
$\{\pm\sqrt{3}\}\times\SO$. Because the boundary of the cylinder
$Z=[-\sqrt{3},\sqrt{3}]\times\SO$ is collared in $Z$, the inclusion
$\Delta_{\mathrm{diag}}\hookrightarrow\mathcal{R}_{\mathrm{br}}$ is a
cofibration, giving
$H_2(\mathcal{R}_{\mathrm{br}};\Z)\cong H_2(\mathcal{R}_{\mathrm{br}},\Delta_{\mathrm{diag}};\Z)\cong H_2(Z,\partial Z;\Z)\cong H_1(\SO;\Z)\cong\Z/2\Z$.
Thus~\eqref{eq:theta-bdry} vanishes. Since $(ba)^{-1}a(ba)=b$ in $B_3$,
conjugation invariance and lift-independence for $b$ give
$\deg_1(a)=\deg_1((ba)^{-1}a(ba))=\deg_1(b)$, so
$\deg_1(w)=(e_1+e_2)\deg_1(b)=e(w)\deg_1(b)$.

For $L_{V^m}$ and $w=abc^{-1}$, every nontrivial representation
$(a,b,c)\in\mathcal{R}_m$ satisfies $\tr(a)=\tr(b)=\tr(c)=s\in[-2,2)$, so
$a,b,c\neq 1$, and $abc^{-1}\neq 1$ because $abc^{-1}$ kills $\pi_1(L_{V^m})$;
thus $\mathcal{R}_m\subseteq\mathcal{A}_{abc^{-1}}$. Write $u=\tr(cb^{-1})$ and
$v=\tr(ab)$. By~\eqref{eq:V-quat} (which uses only $\tr(b)=\tr(c)=s$ and
$\tr(cb^{-1})=u$), $u=1$ forces $V=1$, hence $c=V^m b V^{-m}=b$ and
$u=\tr(1)=2$, a contradiction. Therefore $\mathcal{R}_m$ splits into two clopen
subsets $\mathcal{R}_m^+=\{u>1\}$ and $\mathcal{R}_m^-=\{u<1\}$.

On $\mathcal{R}_m^+$, write $b=\frac{s}{2}+\vec{b}$ and $c=\frac{s}{2}+\vec{c}$
with $|\vec{b}|=|\vec{c}|=\rho(s)=\sqrt{1-s^2/4}$. Antipodal imaginary parts
$\vec{c}=-\vec{b}$ with $\rho(s)>0$ cannot occur, because $c=b^{-1}$ commutes
with $b$, forcing $c=V^m b V^{-m}=b$ and $\vec{b}=0$. Deform $c$ to $b$ at
fixed $(a,b)$ via $c_t=\frac{s}{2}+\vec{c}_t$ ($0\le t\le 1$), where
$\vec{c}_t=\rho(s)\frac{(1-t)\vec{c}+t\vec{b}}{|(1-t)\vec{c}+t\vec{b}|}$ for
$\rho(s)>0$ and $\vec{c}_t=0$ at $s=-2$. This homotopy is continuous across
$s=-2$, keeps $\tr(c_t)=s<2$ (so $c_t\neq 1$), and monotonically increases
$u_t=\tr(c_t b^{-1})\ge u>1$. Equality $c_t=ab$ would require
$u_t=\tr((ab)b^{-1})=s=\tr(ab)=v$; since $aba=bab$ forces either $v=1$
(contradicting $u_t>1$) or $a=b$ with $v=s^2-2=s$, hence $s\in\{-1,2\}$
(contradicting $s<2$ and $u_t>1$), we have $abc_t^{-1}\neq 1$ for all
$t\in[0,1]$. At $t=1$, $c_1=b$ gives $abc_1^{-1}=a$, so $\mathcal{R}_m^+$ lands
in $Y_+=\{(a,b,b) : a\neq 1,\ b\neq 1\}\cong(K\setminus\{1\})^2$, which lies in
$\mathcal{A}_{abc^{-1}}$ and is contractible.

On $\mathcal{R}_m^-$, we cannot have $c=b^{\pm 1}$ (since $c=b$ gives $u=2$ and
$c=b^{-1}$ forces $c=b$, $s=-2$, $u=2$). Hence $s^2-2<u<1$, so $|s|<\sqrt{3}$
and $\vec{b},\vec{c}$ are everywhere linearly independent, determining a
unique Gram--Schmidt rotation $R\in\SO$ with
$(b,c)=(R(b(s)),R(a(s,s^2-u,0)))$. Because $|s|<\sqrt{3}$ implies $s^2-2<1$,
the conditions $a=b$ and $\tr(ab)=1$ partition $\mathcal{R}_m^-$ into two
clopen pieces. Linearly contract $(s_t,u_t)=((1-t)s,(1-t)u)$ to $(0,0)$ inside
the convex region $\{(s',u') : (s')^2-2<u'<1\}$, keeping $R$ fixed and setting
$a_t=b_t$ on the first piece and $a_t=R(a(s_t,1,\beta))$ (at the unique angle
$\beta$ of $R^{-1}(a)$) on the second. Throughout $t\in[0,1]$, $|s_t|<\sqrt{3}<2$
keeps $a_t,b_t,c_t\neq 1$, while $s_t^2-2<u_t<1$ keeps $u_t\notin\{s_t^2-2,1\}$,
preventing $u_t=s_t=v_t$ and hence preventing $c_t=a_t b_t$. At $t=1$
the two maps factor through $\SO$ and $\SO\times S^1$, respectively,
by retaining $R$, or $R$ and $\beta$, and using the formulas at
$(s_t,u_t)=(0,0)$ in $\mathcal{A}_{abc^{-1}}$. These parameter spaces
have $H_2(\SO;\Z)=0$ and $H_2(\SO\times S^1;\Z)\cong\Z/2\Z$.

Thus~\eqref{eq:theta-bdry} vanishes on $\mathcal{R}_m$. Since
$(ba)^{-1}a(ba)=b$ and $V^{-m}c V^m=b$ in $\pi_1(L_{V^m})$, conjugation
invariance and lift-independence for the single element $b\in\pi_1(L_{V^m})$
give $\deg_1(a)=\deg_1(b)=\deg_1(c)$, whence
$\deg_1(abc^{-1})=(1+1-1)\deg_1(b)=\deg_1(b)$. Taking Cartesian products with
$\mathrm{id}_{K^k}$ preserves local degrees and extends the equality to
$M\times K^k$.
\end{proof}

The common degree need not be zero. Take $M=K$ with its given
orientation and $a=b=c=\mathrm{id}_K$. The assignment is a representation
everywhere, the boundary is empty and both degrees equal one.

\section{Elimination of the all-integer family and connection to \texorpdfstring{$P_1$}{P1}}\label{sec:power-family}

Allowing all three rows of $L[w_j]=\langle a,b,c\mid r,R_V,w_j\rangle$ to move
gives a family of power presentations. At $j=2$ we connect the
resulting triple to $(P_1,z)$ by moves in rank three.

\begin{proposition}\label{prop:power-family}
For every $j\in\Z$, put $m=3j-1$. In the fixed free group $F(a,b,c)$, the
triple $(r,R_V,w_j)$ is ordinarily Andrews--Curtis equivalent to
\begin{equation}\label{eq:Tm-triple}
  \big(a^2(bab)^{-1},\ a^m b^{-(2m-1)},\ c\big).
\end{equation}
At $j=2$ ($m=5$), writing $(a,b,c)=(x,y,z)$ and inverting the first generator
via the singleton $z$, $(P_1,z)=(\word{yXYXyxx},\word{YYxyXyx},z)$ is
ordinarily Andrews--Curtis equivalent in $F(x,y,z)$ to
$(\word{XXYxY},\word{XXXXXYYYYYYYYY},z)$ via the $702$-step ($142$-product)
fixed-basis stream \texttt{T5} printed in Subsection~\ref{subsec:cert-streams}.
\end{proposition}

\begin{proof}
Set $h=bz^j\in F(a,b)$, so $w_j=ag^{-1}h$. In $F(a,b,c)$, conjugating
$R_V=c(ng)b^{-1}(g^{-1}n^{-1})$ by $n^{-1}$ and applying the free-word
identity~\eqref{eq:ncn-id} gives $b^{-1}gbc^{-1}bgb^{-1}g^{-1}$, whose conjugate
by $b^{-1}g^{-1}b$ is $c^{-1}(bgb^{-1}g^{-1}b^{-1}gb)$. Modulo $\ncl{r,w_j}$,
we have $g\equiv ha$, $hb\equiv bh$, and $bab^{-1}a^{-1}b^{-1}ab\equiv b$ as in
Lemma~\ref{lem:killers}, so $c^{-1}(bgb^{-1}g^{-1}b^{-1}gb)\equiv c^{-1}hb$. By
Lemma~\ref{lem:donor-spare}(1), holding $r$ and $w_j$ yields the row
$c^{-1}hb$. Invert it and conjugate by $c$ to give $R_2'=c(hb)^{-1}$.

Now hold $r$ and $R_2'$: modulo $\ncl{r,R_2'}$, $c\equiv hb$ and
$hb\equiv D^j b^{2-6j}$ (since $D=(ab)^3$ is central modulo $r$), so
$g=cb^{-1}c\equiv h^2 b$ and $w_j=ag^{-1}h\equiv a b^{-1}h^{-1}\equiv a b^{6j-2}D^{-j}$.
By Lemma~\ref{lem:donor-spare}(1) replace row~$3$ by this last word.
Writing $u=ab$ and $D=u^3$ gives $u b^{6j-3}u^{-3j}$. Conjugate by
$u^{-1}$ and invert to obtain $u^{3j-1}b^{-(6j-3)}=u^m b^{-(2m-1)}$.
With $a=ub^{-1}$ we also have
$r=(ub^{-1})b(ub^{-1})b^{-1}(bu^{-1})b^{-1}=u^2(bub)^{-1}$ as a free word.

In $\langle u,b\mid u^2=bub,\ u^m=b^{2m-1}\rangle$, $u^3$ is central and
$u^{3j-1}=b^{6j-3}$ gives $u=u^{3j}b^{3-6j}$, which commutes with $b$; then
$u^2=bub$ forces $u=b^2$ and $b^{2m}=b^{2m-1}$, so $b=u=1$. Consequently
$(r,(ab)^m b^{-(2m-1)})$ normally generates $F(a,b)$. Holding slots $1$ and $3$
restores slot~$2$ ($c(hb)^{-1}$) to the singleton $c$ by
Lemma~\ref{lem:donor-spare}(1). Interchange slots $2$ and $3$.
Normal generation supplies finite normal expressions for both letters
by definition. Lemma~\ref{lem:one-spare-exchange} now realizes the
shear $(a,b)\mapsto(ab^{-1},b)$ on $(r(a,b),(ab)^m b^{-(2m-1)},c)$,
giving~\eqref{eq:Tm-triple}.

Denote the first generator after this change of basis by $u$.
At $j=2$ ($m=5$), setting $x=u^{-1}$ and $y=b$ writes
$(u^2(bub)^{-1},u^5 b^{-9})$ as $(\word{XXYxY},\word{XXXXXYYYYYYYYY})$. The
eight-edge ($7$-slide) chain \texttt{T5} in Subsection~\ref{subsec:cert-chains}
joins this pair to $P_1$ modulo $\Aut(F_2)$, and compiling the basis changes
via Lemma~\ref{lem:one-spare-exchange} yields the $702$-move stream \texttt{T5}
verified in both directions in Subsection~\ref{subsec:cert-streams}.
\end{proof}

\section{Keeping only the braid relation}\label{sec:braid-only}

Fixing only the single braid relation in
$B=\langle x,y\mid xyx=yxy\rangle$ poses a distinct problem. For
$\mu=x^3 y^{-4}$, a path $(\mu,\T)\AC(x,\T)$ in $B*F_k$ would lift with the
braid relator retained by Lemma~\ref{lem:donor-spare}(1) to stably trivialize
$\mathrm{AK}(3)$. At $k=0$ this fails because the homomorphism
$B\to\SL_2(\Z)$ defined by
\begin{equation}\label{eq:sl2-braid}
  x \longmapsto \begin{pmatrix}1 & 1\\ 0 & 1\end{pmatrix},\qquad
  y \longmapsto \begin{pmatrix}1 & 0\\ -1 & 1\end{pmatrix}
\end{equation}
sends $\mu$ to $\bigl(\begin{smallmatrix}13&3\\4&1\end{smallmatrix}\bigr)$ of
trace $14$, whereas $\tr(x^{\pm 1})=2$. We establish two opposite results delineating
what survives and what collapses for $k\ge 1$. We then quantify the
cost of paths for a family of marks in specified coefficient groups.

\begin{proposition}\label{prop:relative}
Let $H$ be a torsion-free group, let $k\ge 0$, and let $u,v\in H$. Suppose
$(u,\T)$ reaches $(v,\T)$ in $H*F_k$ by a sequence of elementary
Andrews--Curtis moves in which, at every conjugation of a slot~$i$, the
conjugator belongs to the subgroup of $H*F_k$ generated by $H$ together with
the current entries of all slots $j\neq i$. Then $u$ is conjugate to
$v^{\pm 1}$ in $H$.
\end{proposition}

\begin{proof}
The case $k=0$ is immediate; assume $k\ge 1$. Introduce a fresh free generator
$X$ and lift the initial tuple to $(X,\T)$ in $\widetilde{E}=H*F(X,\T)$, with
projection $\pi_u\colon\widetilde{E}\to H*F_k$ fixing $H$ and $\T$ and sending
$X\mapsto u$. Lifting each conjugation of slot~$i$ by the given word in $H$ and
the current lifted entries of slots $j\neq i$ induces an automorphism of
$\widetilde{E}$ fixing $H$ (its explicit inverse conjugates slot~$i$ by the
inverse word, which does not involve slot~$i$). By induction, the final lifted
tuple $(P,Q_1,\dots,Q_k)$ is a free basis of $\widetilde{E}$ relative to $H$
satisfying $\pi_u(P)=v$ and $\pi_u(Q_i)=t_i$ ($1\le i\le k$).

Consequently, $E=\widetilde{E}/\ncl{Q_1,\dots,Q_k}_{\widetilde{E}}$ is the free
product $H*\langle\bar{P}\rangle$. Let $\bar{V}\in E$ be the image of
$Xu^{-1}\in\widetilde{E}$. Killing $\bar{V}$ in $E$ is isomorphic to killing
$Xu^{-1}$ first in $\widetilde{E}$ (via $\pi_u$) and then killing
$\pi_u(Q_i)=t_i$ in $H*F_k$, which yields $H$ via the identity on $H$. Because
$H$ is torsion-free, the surjectivity theorem of Cohen and
Rourke~\cite[Main Theorem, p.~128]{CR2001} implies that $\bar{V}$ is conjugate
in $E=H*\langle\bar{P}\rangle$ to $h\bar{P}^\varepsilon$ for some $h\in H$ and
$\varepsilon\in\{\pm 1\}$.

Now apply two homomorphisms $E\to H$ restricting to $\mathrm{id}_H$:
\begin{enumerate}
\item Killing $\bar{P}$ in $E$ kills $\ncl{P,Q_1,\dots,Q_k}_{\widetilde{E}}=\ncl{X,\T}_{\widetilde{E}}$,
so $X\mapsto 1$ and $\bar{V}\mapsto u^{-1}$, while
$h\bar{P}^\varepsilon\mapsto h$; hence $h$ is conjugate to $u^{-1}$ in $H$.
\item Composing $\pi_u$ with $t_i\mapsto 1$ kills $Q_1,\dots,Q_k$ and descends
to $E\to H$ sending $\bar{V}\mapsto uu^{-1}=1$ and $\bar{P}\mapsto v$; hence
$hv^\varepsilon=1$, so $h=v^{-\varepsilon}$.
\end{enumerate}
Therefore $v^{-\varepsilon}$ is conjugate to $u^{-1}$ in $H$, so $u$ is
conjugate to $v^\varepsilon$ in $H$.
\end{proof}

Putting $\alpha=xyx$ and $\beta=xy$ identifies $B$ with the amalgam
$\langle\alpha,\beta\mid\alpha^2=\beta^3\rangle$ (via $x=\beta^{-1}\alpha$,
$y=\alpha^{-1}\beta^2$). Conjugate each element to cyclically reduced
form. Length at most one puts it in an infinite cyclic factor. A
longer form has powers of unbounded reduced length by the amalgam
normal form. Thus $B$ is torsion-free.
Since~\eqref{eq:sl2-braid}
separates the conjugacy class of $\mu$ from $x^{\pm 1}$,
Proposition~\ref{prop:relative} excludes all such restricted-conjugator paths
between $(\mu,\T)$ and $(x,\T)$ in $B*F_k$ for every $k\ge 0$. It does not
exclude conjugators using a bare generator $t_i$ after $t_i$ has left the span
of $B$ and the other active rows.

\begin{proposition}\label{prop:over}
In $B=\langle\alpha,\beta\mid\alpha^2=\beta^3\rangle$, write
$C=\alpha^2=\beta^3$ and $\mu=x^3 y^{-4}$. Let $\theta\colon B\to H$ be a
homomorphism into a group $H$. If $\theta(C)$ admits a square root or a cube
root in $H$ commuting with $\theta(B)$, or if $\theta(C)$ has finite order in
$H$, then $(\theta(x),t)\AC(\theta(\mu),t)$ in $H*\langle t\rangle$. In the
square-root and cube-root cases, the equivalence uses at most $16$ and $22$
multiplications by conjugates of signed donors, respectively.
\end{proposition}

\begin{proof}
Abbreviate images under $\theta$ by the same symbols. For $n\in B$ put
$U_n=\beta^{-1}n\alpha n^{-1}$. Taking $n=(\alpha\beta)^3$, the identity
$\alpha\beta=Cx^{-1}$ and centrality of $C$ in $B$ give $n=C^3 x^{-3}$ and
$U_n=\beta^{-1}x^{-3}\alpha x^3=xy^{-3}x^3$ (since $\alpha x\alpha^{-1}=y$ and
$\alpha y\alpha^{-1}=x$), whence $\alpha x^3 U_n x^{-3}\alpha^{-1}=y^4 x^{-3}=\mu^{-1}$.
Moreover, for any $n\in B$, killing $U_n$ identifies $\beta=n\alpha n^{-1}$, so
$C=\beta^3=n\alpha^3 n^{-1}=C(n\alpha n^{-1})$, forcing $\alpha=1$ and $\beta=1$;
thus $\theta(B)\le\ncl{U_n}_H$.

\emph{Square-root case ($v\in H$ commutes with $\theta(B)$ and $v^2=C$).}
Set $P=\beta^{-1}t(\alpha v^{-1})t^{-1}v$ and $d=\beta v^{-1}$. Holding $t$,
$x=\beta^{-1}(\alpha v^{-1})v$ reaches $P$ in $2$ signed donor products. Since
$v$ commutes with $\alpha,\beta$ and $(\alpha v^{-1})^2=\alpha^2 v^{-2}=1$, we
have $dP=v^{-1}t(\alpha v^{-1})t^{-1}v$ and $(dP)^2=1$ in $H*\langle t\rangle$,
so $P(dPd^{-1})=d^{-2}=\beta^{-2}v^2=\beta$. Replacing $n$ by
$n_2=n\alpha^{-3}=\prod_{k=1}^3\alpha^k\beta\alpha^{-k}$ leaves $U_{n_2}=U_n$
and expresses $n_2^{-1}$ as a product of $3\times 2=6$ conjugates of $P^{-1}$,
turning $t$ into $s=tn_2^{-1}$ modulo $P$. Holding $s$, $2$ signed donor
products turn $P$ into $\beta^{-1}n_2(\alpha v^{-1})n_2^{-1}v=U_n$. Specializing
$t\mapsto n_2$ in $\beta=P(dPd^{-1})$ gives $\beta=U_n(dU_n d^{-1})$, so $6$
products by conjugates of $U_n$ restore $s$ to $t$, and conjugating $U_n$ by
$\alpha x^3$ and inverting yields $(\mu,t)$ in $2+6+2+6=16$ products.

\emph{Cube-root case ($v\in H$ commutes with $\theta(B)$ and $v^3=C$).}
Set $P=v^{-1}t(\beta^{-1}v)t^{-1}\alpha$ and $d=\alpha^{-1}v$. Holding $t$, $x$
reaches $P$ in $2$ donor products. Since $(\beta^{-1}v)^3=1$,
$Pd=v^{-1}t(\beta^{-1}v)t^{-1}v$ satisfies $(Pd)^3=1$, whence
$P(dPd^{-1})(d^2 Pd^{-2})=d^{-3}=\alpha^3 v^{-3}=\alpha$. Putting
$n'=n^{-1}\beta^3=\prod_{k=1}^3\beta^{-k}\alpha^{-1}\beta^k$ expresses
$(n')^{-1}$ as $3\times 3=9$ conjugates of $P$, turning $t$ into $s=t(n')^{-1}$.
Holding $s$, $2$ donor products turn $P$ into
$Q=v^{-1}n'(\beta^{-1}v)(n')^{-1}\alpha=n^{-1}U_n n$ (using $n'=n^{-1}C$),
$9$ donor products modulo $Q$ restore $s$ to $t$, and conjugating $Q$ by
$\alpha x^3 n$ and inverting yields $(\mu,t)$ in $2+9+2+9=22$ products.

\emph{Finite-order case ($C$ has finite order in $H$).}
Hold $P=\beta^{-1}t\alpha t^{-1}$ (reached from $x$ modulo $t$). In
$E_P=(H*\langle t\rangle)/\ncl{P}$, $\beta=t\alpha t^{-1}$ gives $\alpha$ and
$\beta$ the same finite order $m\ge 1$. From $\alpha^2=C=\beta^3$
we get $m/\gcd(m,2)=m/\gcd(m,3)$. The two divisors coincide and
divide both $2$ and $3$, so $\gcd(m,6)=1$. Choose $r_2,r_3\in\Z$
with $2r_2\equiv 3r_3\equiv 1\pmod{m}$. In $E_P$,
$\beta=\beta^{3r_3}=\alpha^{2r_3}$, so $\langle\alpha\rangle=\langle\beta\rangle$,
$n=\alpha^q$ for some $q\in\Z$, and raising $t\alpha t^{-1}=\alpha^{2r_3}$ to
$3r_2$ gives $t^{-1}\alpha t=\alpha^{3r_2}$. Consequently, in $E_P$,
\[
  \alpha^{-2q} t \alpha^{2q}
  = t(t^{-1}\alpha^{-2q}t)\alpha^{2q}
  = t\alpha^{(-6r_2 + 2)q}
  = t\alpha^{-q} = t n^{-1}.
\]
By Lemma~\ref{lem:donor-spare}(1) and conjugation, holding $P$ turns $t$ into
$tn^{-1}$ in $H*\langle t\rangle$; holding $tn^{-1}$ turns $P$ into $U_n$; and
holding $U_n$ (whose normal closure contains $\theta(B)$) restores $tn^{-1}$ to
$t$ and yields $(\mu,t)$ after conjugation and inversion.
\end{proof}

\begin{corollary}\label{cor:blind-overgroups}
The equivalence $(\theta(x),t)\AC(\theta(\mu),t)$ holds in
$\GL_d(F)*\langle t\rangle$ for every linear representation
$\theta\colon B\to\GL_d(F)$ over an algebraically closed field $F$, in
$Q*\langle t\rangle$ for every finite quotient $Q$ of $B$, and for the images
of $(x,t)$ and $(\mu,t)$ inside $(B*\langle t\rangle)/[N,N]$, where
$N=\ncl{C}_{B*\langle t\rangle}$.
\end{corollary}

\begin{proof}
For $\theta\colon B\to\GL_d(F)$ with $F$ algebraically closed, choose $e=2$ if
$\operatorname{char}(F)\neq 2$ and $e=3$ if $\operatorname{char}(F)=2$. On each
primary component $F[T]/(T-\lambda)^{m_\lambda}$ ($\lambda\in F^\times$) of
$F[\theta(C)]$, lifting an $e$-th root of $\lambda$ via Hensel's lemma (since
$e\in F^\times$) and combining via the Chinese remainder theorem produces a
polynomial $v\in F[\theta(C)]$ with $v^e=\theta(C)$. Thus $v$ is
invertible and commutes with $\theta(B)$. Proposition~\ref{prop:over}
applies, as it does to
every finite quotient $Q$.

In $\Gamma=(B*\langle t\rangle)/[N,N]$ denote the abelian image
of $N$ again by $N$. Hold $P=\beta^{-1}t\alpha t^{-1}$
(obtained from $x$ modulo $t$). Modulo $P$, $\beta\equiv t\alpha t^{-1}$ gives
$C=\beta^3\equiv tC\alpha t^{-1}$, so $\alpha\equiv\alpha_*=C^{-1}t^{-1}Ct\in N$
and $\beta\equiv\beta_*=tC^{-1}t^{-1}C\in N$. Substituting $\alpha_*,\beta_*$
into $n=(\alpha\beta)^3$ defines $n_*\in N$ with $n\equiv n_*\pmod{\ncl{P}_\Gamma}$,
allowing $t$ to be replaced by $s=tn^{-1}n_*$ modulo $P$. In
$\Gamma/\ncl{s}_\Gamma$, $t=n_*^{-1}n$; because $n\in B$ commutes with $C$ and
$n_*^{-1},C\in N$ commute in $\Gamma$ ($[N,N]=1$), $t$ commutes with $C$,
forcing $\alpha_*=\beta_*=n_*=1$, $t=n$, and $P\equiv U_n$. Replacing $P$ by
$U_n$ modulo $s$ and restoring $s$ to $t$ modulo $U_n$ (which kills $B$, hence
$C$ and $n_*$) yields $(\mu,t)$ in $\Gamma$. (Taking $\ncl{C}_B$ instead of
$N=\ncl{C}_{B*\langle t\rangle}$ would be vacuous because $\ncl{C}_B=\langle C\rangle$
is already abelian.)
\end{proof}

\subsection*{Counting products with a free spare}
Write $\mu_j=x^jy^{-(j+1)}$ for $j\in\Z$, so $\mu_3=\mu$.
In $H*F_h$ call $H$ the coefficient group. For the following
bounds charge one for $R_i\gets R_iR_l$ with $i\ne l$. Inversions
and conjugations of individual rows by elements of $H$ are free.
There are no other free moves. In particular, to append
$[c,\delta]_Z=cZ^\delta c^{-1}$ with $c\in H$, $\delta=\pm1$ and
$Z$ another current row, prepare the donor by inversion if needed
and conjugation, multiply once, then undo the preparation.
Every spare starts and ends at its own free generator.

\begin{proposition}\label{prop:central-cost}
Let $\theta\colon B\to H$ be a homomorphism and abbreviate images
by the same letters. Each of the following paths takes $(x,t)$ to
$(\mu_j,t)$ with one free spare.
\begin{enumerate}
\item If $C$ has order $k<\infty$ in the image, the path in
$\theta(B)*\langle t\rangle$ uses only coefficients in $\theta(B)$
and at most
\[
  4+2|j|\min\{2^{1+\nu_2(k)},3^{1+\nu_3(k)}\}
\]
products, where $\nu_p(k)$ is the exponent of $p$ in $k$.
\item For any family $\theta_i\colon B\to\GL_{d_i}(F_i)$ over
algebraically closed fields take $\theta=(\theta_i)_i$ and
$H=\prod_i\GL_{d_i}(F_i)$. In $H*\langle t\rangle$ at most
$8+10|j|$ products suffice. The coefficients may be chosen
independently in the factors of the full product.
\end{enumerate}
\end{proposition}

\begin{proof}
We first carry $(x\eta,t)$ to $(\mu_j^{-1}\eta,t)$, allowing an
extra coefficient $\eta$ so that we can later work on two blocks
in succession. Take $e=2$ or $3$, $s=e^a$ with $a\ge0$ integral
and $r=es$. Suppose $v\in H$ centralizes the image with $v^r=C^s$,
and $\eta\in H$ commutes with the image and $v$. Set
$n=(\alpha\beta)^j$ and choose the entries of the following array.
\[
\begin{array}{c|ccc|cc}
e& L & J & R & D & w\\ \hline
2&\beta^{-1}&\alpha v^{-1}&v\eta&\beta&n\\
3&v^{-1}&\beta^{-1}v&\alpha\eta&\alpha&n^{-1}
\end{array}
\]
Then $x\eta=LJR$, $J^r=1$ and $D^{5-e}=C$. Put
$P=LtJt^{-1}R$ and $d=(LR)^{-1}$. Since $Pd=LtJt^{-1}L^{-1}$,
\begin{equation}\label{eq:cost-block}
 \prod_{i=0}^{r-1}[d^i,+1]_P=(Pd)^r d^{-r}=(LR)^r=D^s\eta^r.
\end{equation}
Indeed the last power is $\beta^{-2s}C^s\eta^{2s}$ or
$C^{-s}\alpha^{3s}\eta^{3s}$. No coefficient has passed through $t$.

Read $w$ in the letters $\alpha,\beta$ and their inverses, using
the indicated power or its inverse. At each $D^\delta$ record
$pD^\delta p^{-1}$, where $p$ is the product of all preceding
letters other than $D^{\pm1}$. These $|j|$ factors in order,
followed by the total power of the other letter, multiply to $w$.
That final power commutes with $J$. Choose $\epsilon=\pm1$ with
$\epsilon s\equiv1\pmod{5-e}$, possible since $2\equiv-1\pmod3$
and $3\equiv1\pmod2$. Let $m$ be the ordered product of the factors
$p(D^s\eta^r)^{\epsilon\delta}p^{-1}$. The changes are powers of
$C$ and $\eta$, so $K=mJm^{-1}=wJw^{-1}$.

Expand each factor of $m$ by~\eqref{eq:cost-block}, with
conjugators $pd^i$. For a negative exponent reverse the block and
negate the signs. This defines a list $\mathcal L(P)$ of $r|j|$
signed donors whose product is $m$, empty for $j=0$.
An inverse list also reverses order and negates all signs.
Use these four steps.
\begin{enumerate}
\item Append $[(JR)^{-1},+1]_t[R^{-1},-1]_t$ to $x\eta$, giving $P$.
\item Append $\mathcal L(P)^{-1}$ to $t$, giving $u=tm^{-1}$.
\item Now $P=LuKu^{-1}R$. Append
$[R^{-1},+1]_u[(KR)^{-1},-1]_u$ to $P$, giving $Q=LKR$.
\item Append $\mathcal L(Q)$ to $u$, restoring $t$. Indeed evaluation
at $t=m$ fixes the coefficients, sends $P$ to $Q$ and proves that
$\mathcal L(Q)$ multiplies to $m$. The donor list performs the move.
\end{enumerate}
For $U_n=\beta^{-1}n\alpha n^{-1}$ we have $Q=U_n\eta$ if $e=2$
and $Q=n^{-1}U_n n\eta$ if $e=3$. Conjugate the latter by $n$.
As $\alpha\beta=Cx^{-1}$, we have $U_n=xy^{-j}x^j$. Conjugating
$U_n\eta$ by $\alpha x^j$ gives $\mu_j^{-1}\eta$.
The total is $4+2r|j|$ products including restoration.

For (1) take $\eta=1$, $s=e^{\nu_e(k)}$ and $v=C^b$ with
$eb\equiv1\pmod{k/s}$, including modulus one. Then $k\mid s(eb-1)$,
so $v^r=C^s$. Choose the cheaper degree and invert the first row.
For example at $k=6$, $j=3$, the two counts are $28$ and $58$.

For (2) put the factors of characteristic different from two in
$H_2$ and the others in $H_3$. Within $H_e$ use the commuting
$e$-th roots from Corollary~\ref{cor:blind-overgroups} with $s=1$.
Extend each block by the identity on the other block, writing
$x_e,\mu_{j,e}$ for the corresponding images. In the single free
product $(H_2\times H_3)*\langle t\rangle$ the two stages give
\[
 (x_2x_3,t)\longrightarrow(\mu_{j,2}^{-1}x_3,t)
 \longrightarrow(\mu_{j,2}^{-1}\mu_{j,3}^{-1},t).
\]
Here $\eta=x_3$ and then $\eta=\mu_{j,2}^{-1}$. Each stage restores
the same $t$. Invert the first row once at the end. The sum is
$(4+4|j|)+(4+6|j|)$, giving $38$ for $j=3$. Empty blocks can be skipped.
\end{proof}

The second construction makes no general inference inside the joint
image and gives no continuous choice of roots. Checking the two
projections separately would miss, for instance, the commutator
of $a$ and $tbt^{-1}$ for nonidentity $a\in H_2$, $b\in H_3$.
It has eight reduced syllables but dies in both projections.

\subsection*{Product counts with conjugation by coefficients alone}
We now let $k$ denote a central order and $h$ the number of free
spares. The following argument adapts methods from three companion
manuscripts. For syllable equations and minors see \emph{Ordinary
Andrews--Curtis moves, quantitative stabilization costs, and proved
limitations of tests}, Lemmas~6.8--6.9 and Proposition~6.10.
For recording rows and changing cyclic levels see \emph{Akbulut--Kirby
pairs with a relation and their cyclic levels}, Lemmas~5.3, 6.1--6.2
and Theorem~7.1, and \emph{Bounded Andrews--Curtis paths along one
or several powers}, Theorem~6.1. Here a height must agree modulo
six with a nonabelian coordinate. We give the argument in full.

\begin{corollary}\label{cor:coefficient-cost}
For $k\ge1$ and $h\ge0$ integers set
\[
 B_k=B/\langle C^k\rangle,\qquad
 m(k)=\min\{2^{\nu_2(k)},3^{\nu_3(k)}\}.
\]
Fix $j\in\Z\setminus\{0,-1\}$. In $B_k*F_h$ consider paths from
$(x,\T)$ to $(\mu_j,\T)$ allowing only inversion, conjugation by
elements of $B_k$ and right multiplication by another row.
Every such path with $b$ products satisfies
\[
                        m(k)<2\cdot3^{3b}.
\]
Let $a_h(k)$ be the minimum product count, infinite if no path
exists, and $a_*(k)=\min_{h\ge0}a_h(k)$. For $a=a_h$ with $h\ge1$,
or $a=a_*$, we have
\[
 \log_{27}(m(k)/2)<a(k)
 \le 4+2|j|\min\{2^{1+\nu_2(k)},3^{1+\nu_3(k)}\}
 \le 4+6|j|m(k).
\]
Thus on any set of levels these costs are bounded exactly when
$m(k)$ is bounded, even if the positive padding varies with $k$.
With no spares $a_0(k)=\infty$. For the exceptional indices
$j=0,-1$ the costs are zero at every padding.
\end{corollary}

\begin{proof}
Write $\Delta=C_2*C_3$ with generators $a,d$ of orders $2,3$.
Let $\sigma\colon\Delta\to\Z/6$ send $a,d$ to $3,2$.
Sending $\alpha,\beta$ to $(a,3),(d,2)$ identifies $B_k$ with
\begin{equation}\label{eq:cost-height}
 \{(w,r)\in\Delta\times\Z/(6k):r\equiv\sigma(w)\pmod6\}.
\end{equation}
We call $w$ the shape and $r$ the height. The kernel of the shape
projection is generated by $C$, since killing $C$ gives $\Delta$.
Its image $(1,6)$ detects the remaining powers modulo $k$ and
adjusts the height of any lift of a shape to every allowed value.
Thus $C$ has order $k$ and $B_k$ is infinite. Using integral
heights gives $B$ by the same argument.

\emph{Recording a path.}
Write row $i$ as $g_i V_i^{s_i}g_i^{-1}$ with $g_i\in B_k$ and
$s_i=\pm1$. Start with the initial rows as $V_i$, $g_i=1$, $s_i=1$.
Free moves change only $g_i,s_i$. For a product into row $i$ from
row $l$, put $u=g_i^{-1}g_l$ and record three binary products
\begin{equation}\label{eq:cost-record}
 W_1=uV_l^{s_l},\qquad W_2=W_1u^{-1},\qquad W_3=V_i^{s_i}W_2.
\end{equation}
Use both old signs, then set $V_i=W_3$, $s_i=1$ and retain $g_i$.
In particular a negative recipient never forces a spare letter into
its conjugator. With unrestricted conjugations this same recording
works with ambient $g_i,u$, which need no longer be coefficients.

\emph{Changing heights.}
Seek an odd map $\phi\colon\Z/(6k)\to\Z$ fixing zero and preserving
residues modulo six. In each reduced free-product word replace
$(w,r)$ by $(w,\phi(r))$ as in~\eqref{eq:cost-height}, leave the
$F_h$ syllables intact and multiply in $B*F_h$. The resulting map
$\Phi$ respects inverses. In each recorded product first cancel
the maximal block of whole inverse syllables at the join. At most
one merge remains. For a coefficient merge require
$\phi(r)+\phi(s)=\phi(r+s)$, even if a height is zero. The shapes
multiply unchanged. A free-group merge needs no equation. Further
cancellations after substitution are harmless by associativity.

For any such solution replay~\eqref{eq:cost-record} on the
substituted stored rows. Invert the recipient if indicated,
prepare the donor with its sign and the coefficient $\Phi(u)$,
multiply once and undo the donor preparation. The next stored
rows are correct, without requiring $\Phi(u)=\Phi(g_i)^{-1}\Phi(g_l)$.
At an endpoint $z=\mu_j$ or $t_i$ the stored row satisfies
\[
 \Phi(g^{-1}z^\delta g)=\Phi(g)^{-1}\Phi(z)^\delta\Phi(g).
\]
Indeed for the mark, coefficient conjugation changes only the shape
by conjugacy, and oddness handles the sign. For a spare the middle
free syllable is unchanged. Thus free moves restore the substituted
endpoints with no extra equations, independently of $h$.

\emph{An integral solution.}
Suppose $m(k)\ge M=2\cdot3^{3b}$. Use variables for all nonzero
heights in the merges and for $1,3k$, identifying negatives by
sign. Set the value at zero to zero and impose $2z_{3k}=0$ for
the unique nonzero self-negative height. Leave $z_1$ free of
any prescribed value. The homogeneous system $Hz=0$ has a
solution modulo $6k$ given by the vector $z_0$ of representative
heights. Each of at most $3b$ merge rows has norm at most three,
including repeated columns, and the involution row has norm two.
Hadamard's inequality bounds every minor in absolute value by $M$.

In Smith form $UHV=S$ with $U,V$ integral unimodular, the product
of the positive diagonal entries divides every maximal-rank minor.
A nonzero such minor exists, so each positive entry $d_i$ is at
most $M$. For $y=V^{-1}z_0$ we have $6k\mid d_i y_i$. For $p=2,3$,
\[
 p^{\nu_p(d_i)}\le d_i\le M\le p^{\nu_p(k)}.
\]
Hence $6\mid y_i$ in each constrained coordinate. Zero these
coordinates and retain the free ones. Applying $V$ now gives an
integral kernel vector congruent to $z_0$ modulo six. The forced
value zero at $3k$ is compatible since $k$ is even. Fill unused
sign pairs by opposite integer representatives.

\emph{Shifted endpoints.}
Write $\phi(1)=1+6q$. The heights of $x,\mu_j$ are $1,-1$,
so the replay over $B*F_h$ runs from $(xC^q,\T)$ to
$(\mu_j C^{-q},\T)$. Proposition~\ref{prop:relative} applies
because $B$ is torsion-free and all conjugators are coefficients.
It requires no normal generation by the shifted marks. It forces
conjugacy up to inversion, whereas~\eqref{eq:sl2-braid} sends
$C$ to $-I$ and gives the marks absolute traces $2$ and
$2+j(j+1)$, respectively. This contradiction proves the strict bound.

For the upper bound use Proposition~\ref{prop:central-cost}(1)
with any further spares idle. Choosing the prime attaining $m(k)$
gives the coarser estimate. These bounds are uniform in $h\ge1$,
and a finite minimum over padding is attained by well-ordering.
At $h=0$ there is no donor. The projective representation through
$\Delta$ distinguishes the same absolute traces even for odd $k$.
Finally $\mu_{-1}=x^{-1}$ and $\mu_0=y^{-1}$, and conjugation by
$\alpha$ interchanges $x,y$.
\end{proof}

For example $m(k)=1$ at all prime powers, while at $k=6^n$ the
positive or optimized cost exceeds $(n-1)\log_{27}2$. The group
matters. In the cyclic quotient $\Z/(6k)$ with $x,y\mapsto1$,
$C$ still has order $k$ and inversion already suffices.

To keep the marks unchanged in this substitution one would impose
$\phi(1)=1$. The lower bound instead permits opposite central
shifts. With arbitrary conjugators the recorded products can still
be transported, but Proposition~\ref{prop:relative} need not apply.
Even the intermediate rule allowing the base and the other current
rows has a difficulty. The recorded products do not track an
expression of arbitrary length in those rows, so they give no
guarantee of preserving membership in the required subgroup.
We obtain no growing lower bound for either broader convention.

\section{Boundaries of the results, verification, and reproducibility}\label{sec:boundaries}

We conclude by recording the exact boundaries of the relative obstructions and
the deterministic verification procedure for Appendix~\ref{app:certificates}.

\subsection*{Births, deaths, blank rows, and scope limits}
Allowing dynamic births and deaths of fresh generator--singleton pairs
$(t_i,t_i)$ during a finite move sequence does not escape the fixed-base
comparisons of Theorem~\ref{thm:main}, Proposition~\ref{prop:split}, or
Theorem~\ref{thm:frozen}. Assign a distinct letter to each birth.
When a singleton is deleted its letter must have disappeared from
every other row. Carry each pair idly before birth and after death,
renaming letters consistently and permuting the spare slots at the
ends as necessary. The entire path then takes place over the same
fixed base group ($G$, $H$ or $G_W$) with finitely many free letters.

By contrast, adjoining a \emph{blank} identity row $1$ in a fixed group $\Gamma$
(topologically, wedging $L[u]$ with $S^2$ rather than adding a cancelling
$(1,2)$-pair) destroys every distinction between killers $u,v\in\Gamma$:
Lemma~\ref{lem:donor-spare}(1) immediately gives
$(u,1)\AC(u,v)\AC(1,v)\AC(v,1)$. Stream \texttt{CONTROL94} in
Subsection~\ref{subsec:cert-controls} illustrates the difference concretely on
reversed $\mathrm{AK}(3)$: starting from $(\word{xxxYYYY},\word{xyxYXY},1)$
versus $(\word{xxxYYYY},\word{xyxYXY},\word{z})$, the same $94$ instructions
conjugate the braid row at step~$15$, turn slot~$3$ into $\word{y}$ versus
$\word{zy}$ at step~$22$, and terminate at $(1,\word{x},\word{y})$ in the blank
case but at reduced words of lengths $(35,10,2)$ in the genuine singleton case.

Finally, we reiterate three open boundaries:
\begin{enumerate}
\item No claim is made regarding automorphisms of $\pi_1(L)*F_k$ that move
$\pi_1(L)$ nontrivially, nor regarding higher-dimensional manifold thickenings
or handlebody embeddings.
\item Neither Theorem~\ref{thm:frozen} nor Proposition~\ref{prop:zero} decides
unrestricted ordinary or stable Andrews--Curtis triviality of $P_1$,
$\mathrm{AK}(3)$, or the unsolved members of~\eqref{eq:Tm-triple}.
\item Over $B=\langle x,y\mid xyx=yxy\rangle$, whether $(x^3 y^{-4},\T)\AC(x,\T)$
holds for some $k\ge1$ in $B*F_k$ using unrestricted conjugators
remains open here. By Corollary~\ref{cor:blind-overgroups} and
Proposition~\ref{prop:over}, testing this path after mapping the
base to a group where the image of $C$ has finite order or a square
or cube root centralizing the base image cannot rule it out.
The growth result in Corollary~\ref{cor:coefficient-cost} applies
only to conjugation by coefficients in the specified central quotients.
\end{enumerate}

\subsection*{Reproducing the finite algebraic and certificate checks}
Appendix~\ref{app:certificates} prints the complete discrete witness data used
in Theorem~\ref{thm:frozen}, Proposition~\ref{prop:power-family}, and the
control remarks:
\begin{enumerate}
\item In Subsection~\ref{subsec:cert-normal}, multiply the listed $(5,5)$ and
$(7,6)$ signed conjugates $g R_j^\varepsilon g^{-1}$ in $F(x,y)$ and freely
reduce to obtain $\word{x}$ and $\word{y}$ for $P_1$ and $\mathrm{AK}(3)$.
\item In Subsection~\ref{subsec:cert-chains}, verify each edge of the chains
\texttt{P1} ($4$ edges, $2$ slides), \texttt{AK3} ($5$ edges, $3$ slides), and
\texttt{T5} ($8$ edges, $7$ slides) by cyclic reduction and ordered application
of the printed two-letter Nielsen substitutions.
\item In Subsection~\ref{subsec:cert-streams}, initialize $U$ to the three
\texttt{START} words in $F(x,y,z)$, execute each token (\texttt{I}$i$,
\texttt{M}$ij$ with $i\neq j$, \texttt{C}$i$\texttt{:}$h$) followed by free
cancellation of adjacent inverse letters, confirm equality with \texttt{GOAL}
at the end (and that from index \texttt{last\_block} onward only slot~$1$ is
modified in \texttt{P1} and \texttt{AK3}), and reverse the stream by executing
the inverse tokens in reverse order from \texttt{GOAL} back to \texttt{START}.
\item For the polynomials in Sections~\ref{sec:signed-degree} and~\ref{sec:frozen},
evaluate the relation differences~\eqref{eq:cV-Vb} and~\eqref{eq:stev-phi} in
the four-dimensional $\R[s,u]$-module $\operatorname{span}(1,b,c,bc)$ using
$b^2=sb-1$, $c^2=sc-1$, and $cb=s(b+c)-u-bc$, and evaluate the cubic
$u^3-3u+1$ and sextic~\eqref{eq:stev-sextic} at the rational endpoints of their
listed disjoint isolating intervals to verify strict sign changes.
\end{enumerate}

\appendix
\section{Printed algebraic and move certificates}\label{app:certificates}
All words below use positive generators \texttt{x}, \texttt{y}, \texttt{z} and their
respective inverses \texttt{X}, \texttt{Y}, \texttt{Z}, corresponding to $(a,b,c)=(x,y,z)$.
In the fixed-basis rank-three streams of Subsection~\ref{subsec:cert-streams},
row indices are $0,1,2$ (subtract one from the slot numbers of Theorem~\ref{thm:frozen}). \texttt{I}$i$ replaces row $U[i]$ by $U[i]^{-1}$,
\texttt{M}$ij$ ($i\neq j$) replaces $U[i]$ by the freely reduced product $U[i]U[j]$,
and \texttt{C}$i$\texttt{:}$h$ replaces $U[i]$ by the freely reduced conjugate
$h\,U[i]\,h^{-1}$.

\subsection{Normal-generation factorizations}\label{subsec:cert-normal}
For a pair $(R_0,R_1)$ in $F(x,y)$, each triple $(j,\varepsilon,g)$ denotes the
signed conjugate $g\,R_j^{\varepsilon}\,g^{-1}$ ($j\in\{0,1\}$, $\varepsilon\in\{+,-\}$,
empty conjugator written \texttt{1}), multiplied left to right in $F(x,y)$.
{\footnotesize\begin{verbatim}
NORMAL P1 R0=yXYXyxx R1=YYxyXyx
  x = (0,+,Yx) (1,-,Y) (0,-,YYxx) (1,+,YYxyy) (1,+,1)
  y = (1,+,XX) (0,-,X) (1,-,Xy) (0,+,XYx) (0,+,Y)
NORMAL AK3 R0=xyxYXY R1=xxxYYYY
  x = (0,+,YX) (1,-,YX) (1,+,Y) (1,-,1) (0,+,YX) (0,+,YXy)
      (0,+,YXyy)
  y = (1,-,1) (1,+,x) (1,-,xy) (0,+,1) (0,+,y) (0,+,yy)
END_NORMAL
\end{verbatim}}

\subsection{Short cyclic-slide and Nielsen-basis chains}\label{subsec:cert-chains}
For each chain edge, \texttt{SLIDE(i,A,B)} checks that \texttt{A} and \texttt{B} belong
to the cyclic-or-inverse classes of rows $i$ and $1-i$ of the current pair and
replaces the pair by $(AB,B)$ (or \texttt{NONE} when no row product is taken).
Applying the listed two-letter Nielsen substitutions in order to the target pair
produces the same unordered pair of cyclic-or-inverse classes.
{\footnotesize\begin{verbatim}
CHAIN P1 edges=4
  E1: (xyxYXY,YYxxYxxYXXy) | NONE | [x,yX;x,yX] ->
      (XXXXYYY,XXXYxyxY)
  E2: (XXXXYYY,XXXYxyxY) | SLIDE(0,XXXYYYX,yXYXyxxx) |
      [x,yX;xy,y] -> (XXYXyxy,XYxYXyy)
  E3: (XXYXyxy,XYxYXyy) | SLIDE(0,XyxyXXY,yXyxYYx) | [x,Yx] ->
      (XXYxyxY,XYxYXyy)
  E4: (XXYxyxY,XYxYXyy) | NONE | [] -> (XXYxyxY,XYxYXyy)
CHAIN AK3 edges=5
  E1: (xyxYXY,XyxYXyxYXYxyXYxyX) | NONE | [x,yX;xy,y] ->
      (XXYxY,XXYxyXYxyyyxYXyxY)
  E2: (XXYxY,XXYxyXYxyyyxYXyxY) |
      SLIDE(1,XXYxyXYxyyyxYXyxY,yXyxx) | [xY,y;x,yx;xy,y;xy,y]
      -> (XXXYxyxY,XYYXyxYxy)
  E3: (XXXYxyxY,XYYXyxYxy) | SLIDE(1,XYxyyxYXy,xxyXYXyx) |
      [x,yx;x,yx] -> (XXXyxYXyy,XYXyxy)
  E4: (XYXyxy,XXXyxYXyy) | SLIDE(1,XYxxxYYxy,YXYxyx) | [] ->
      (XXXXyyy,XYXyxy)
  E5: (XYXyxy,XXXXyyy) | NONE | [y,x] -> (XXXyyyy,XYXyxy)
CHAIN T5 edges=8
  E1: (XXYxY,XXXXXYYYYYYYYY) | SLIDE(1,XXXXXYYYYYYYYY,yXyxx) |
      [] -> (XXXYYYYYYYYXy,XXYxY)
  E2: (XXYxY,XXXYYYYYYYYXy) | SLIDE(1,XXXYYYYYYYYXy,YXXYx) |
      [] -> (XXXYXXYYYYYYYY,XXYxY)
  E3: (XXYxY,XXXYXXYYYYYYYY) | SLIDE(1,XXYYYYYYYYXXXY,yXyxx) |
      [] -> (XXXXYYYYYYY,XXYxY)
  E4: (XXYxY,XXXXYYYYYYY) | SLIDE(1,XXXXYYYYYYY,yXyxx) | [] ->
      (XXYYYYYYXy,XXYxY)
  E5: (XXYxY,XXYYYYYYXy) | SLIDE(1,XXYYYYYYXy,yXyxx) | [] ->
      (XXYxY,XYYYYYXyy)
  E6: (XXYxY,XYYYYYXyy) | SLIDE(1,XyyXYYYYY,yXyxx) |
      [y,x;xy,y;xy,y;xy,y] -> (XXXyxYxy,XXYXyxy)
  E7: (XXYXyxy,XXXyxYxy) | SLIDE(0,XXYXyxy,YXyXYxxx) | [x,Yx]
      -> (XXYxyxY,XYxYXyy)
  E8: (XXYxyxY,XYxYXyy) | NONE | [] -> (XXYxyxY,XYxYXyy)
\end{verbatim}}

\subsection{Fixed-basis rank-three elementary streams}\label{subsec:cert-streams}
Each stream runs forward from \texttt{START} to \texttt{GOAL} in $F(x,y,z)$ without
generator substitutions, and its formal inverse runs backward from \texttt{GOAL} to \texttt{START}.
{\footnotesize\begin{verbatim}
STREAM P1 steps=291 products=67 last_block=280
START yXYXyxx YYxyXyx z
GOAL  xyxYXY zyzYZY YYxxZ
I2 C2:Z M21 C2:z I2 I2 C2:YXyxZ M21 C2:zXYxy I2 C2:XXyy M20
C2:YYxx C2:y M21 C2:Y I2 C2:XXYxyxYXyxZ M20 C2:zXYxyXYXyxx I2
I0 C0:zY M02 C0:yZ I0 I0 C0:zyzY M02 C0:yZYZ I0 C0:xx M02
C0:XX C0:x M02 C0:X C1:xyXyx M12 C1:XYxYX I1 C1:zYZyy M12
C1:YYzyZ I1 C1:x M12 C1:X I2 C2:Zy M20 C2:Yz I2 C2:ZYzyzYZyzX
M21 C2:xZYzyZYZyz C2:ZZYzyyzYZyzX M20 C2:xZYzyZYYZyzz I2
C2:YYZyy M21 C2:YYzyy I2 I2 M21 I2 I2 I2 C2:zz M21 C2:ZZ I2
C2:ZZYzYZyyzzx M20 C2:XZZYYzyZyzz I2 I2 C2:ZYYZyyzzx M21
C2:XZZYYzyyz I2 C2:Zyz M20 C2:ZYz C2:y M20 C2:Y I2 C2:Yx M21
C2:Xy I2 I2 C2:YZyzYx M21 C2:XyZYzy I2 C2:ZZyy M20 C2:YYzz
C2:y M21 C2:Y I2 C2:ZZYzyzYZyzYx M20 C2:XyZYzyZYZyzz I2 I0
C0:X M02 C0:x I0 I0 C0:XyyX M02 C0:xYYx I0 C0:zz M02 C0:ZZ
C0:z M02 C0:Z C1:zyZyz M12 C1:ZYzYZ I1 C1:XYxyy M12 C1:YYXyx
I1 C1:z M12 C1:Z I2 C2:Yxy M20 C2:YXy I2 C2:YxYXyyXYxyXyZ M21
C2:zYxYXyxYYxyXy C2:YxYxYXyyyXYxyXyZ M20 C2:zYxYXyxYYYxyXyXy
I2 C2:YYYxyy M21 C2:YYXyyy I2 I2 M21 I2 I2 C2:Yxy M20 C2:YXy
I2 C2:YxYXyyXYxyZ M21 C2:zYXyxYYxyXy I2 I2 C2:YxYxYXyyyXYxyZ
M20 C2:zYXyxYYYxyXyXy I2 C2:YYYxyy M21 C2:YYXyyy M21 I2 C2:xZ
M20 C2:zX I2 I2 C2:YxYxyXyXyxZ M20 C2:zXYxYxYXyXy I2 C2:YXy
M21 C2:Yxy C2:Xy M20 C2:Yx I2 C2:YxYXYxyyXyXyxZ M21
C2:zXYxYxYYXyxyXy I2 C2:Yxy M20 C2:YXy I2 C2:YxYXyyXYxyxZ M21
C2:zXYXyxYYxyXy I2 I2 C2:YxYxYXyyyXYxyxZ M20
C2:zXYXyxYYYxyXyXy I2 C2:YYYxyy M21 C2:YYXyyy M21 C2:XyXy M21
C2:YxYx I2 C2:YxYxYXYxyyXyxZ M20 C2:zXYxYYXyxyXyXy I2 I2
C2:YxYYYxyyXyxZ M21 C2:zXYxYYXyyyXy I2 C2:YxyXy M20 C2:YxYXy
C2:y M20 C2:Y I2 C0:xx C1:xx I1 I0 C1:xyXX I1 C0:xxYXyXXX I0
C0:xxYXYxyXyXyxYxyXX M01 C0:xxYXyXYxYxYXyxyXX I0 C1:xxxyXX I1
C0:xxYxY C1:XXX I1 C0:XYxxYxxYXyXXX I0 C0:XYxyxYxyXXyXXyx M01
C0:XYxxYxxYXyXYXyx I0 I1 C0:X C1:xyxY C0:YYxxYxxY I1
C0:xyxYXYYYxxYxxYXXy I0 C0:xyxYXYYxxyXXyXXyyyxyXYX M01
C0:xyxYXYYYxxYxxYXXyyxyXYX I0 C0:YxxyXXyXXyyyxyXYX I1
C1:YxxyXXyXXyy I1 C1:YxxyXXyXXyyyxyXYXYYxxYxxYXXy M10
C1:YxxyXXyXXyyxyxYXYYYxxYxxYXXy I1 C1:YYxxYxxYXXy I1 I0
C0:YxxyXXyXXyyyxyXYX M01 C0:xyxYXYYYxxYxxYXXy I0 I1 M12 I1 I1
C1:YZ M12 C1:zy I1 C1:zXXy M12 C1:YxxZ
END_STREAM P1
\end{verbatim}}

{\footnotesize\begin{verbatim}
STREAM AK3 steps=501 products=102 last_block=466
START xyxYXY xxxYYYY z
GOAL  xyxYXY zyZYzyZYzYZyzYZyzY XyZ
I2 C2:YYxyZ M20 C2:zYXyy I2 I2 C2:yxyxYXYYYxyZ M20
C2:zYXyyyxyXYXY I2 I2 C2:yxyxxYXYYYxyZ M20 C2:zYXyyyxyXXYXY I2
M21 I2 C2:yyyyXYYYxyZ M21 C2:zYXyyyxYYYY I2 C2:xy M21 C2:YX I2
C2:yxyZ M20 C2:zYXY I2 C0:xyxYXY M02 C0:yxyXYX C0:xYXY M02
C0:yxyX I0 C0:zyZYZ M02 C0:zyzYZ I0 C1:xxxYYYY M12 C1:yyyyXXX
C1:xxYYYY M12 C1:yyyyXX C1:xYYYY M12 C1:yyyyX I2 C2:zy M20
C2:YZ I2 C2:yzyX M21 C2:xYZY I2 C2:y M21 C2:Y I2 C2:yyyZYYYzyX
M21 C2:xYZyyyzYYY I2 C2:zy M20 C2:YZ I2 I2 C2:Yzy M20 C2:YZy
I2 I2 C2:YYzy M20 C2:YZyy I2 I2 I2 C2:YYX M20 C2:xyy I2 I2
C2:yzyzYZYYYX M20 C2:xyyyzyZYZY I2 I2 C2:yzyzzYZYYYX M20
C2:xyyyzyZZYZY I2 C2:YZ M21 C2:zy I2 C2:yyyyZYYYX M21
C2:xyyyzYYYY I2 M21 C0:yzYZY M02 C0:yzyZY I0 C0:xZXZ M02
C0:zxzX I0 I0 C0:xzxZXZ M02 C0:zxzXZX I0 I1 C1:xZZZ M12
C1:zzzX I1 I1 C1:xxZZZ M12 C1:zzzXX I1 I1 C1:xxxZZZ M12
C1:zzzXXX I1 I1 C1:xxxxZZZ M12 C1:zzzXXXX I1 C2:xY M21 C2:yX
I2 C2:Z M21 C2:z I2 C2:xxxZXXXY M21 C2:yxxxzXXX I2 M20 I2 I2
C2:X M20 C2:x I2 I2 C2:XX M20 C2:xx I2 I2 I2 C2:XXzxY M20
C2:yXZxx I2 I2 C2:xzxzXZXXXzxY M20 C2:yXZxxxzxZXZX I2 I2
C2:xzxzzXZXXXzxY M20 C2:yXZxxxzxZZXZX I2 M21 I2 C2:xxxxZXXXzxY
M21 C2:yXZxxxzXXXX I2 C2:zx M21 C2:XZ I2 C2:xzxY M20 C2:yXZX
I2 C0:zxzXZX M02 C0:xzxZXZ C0:zXZX M02 C0:xzxZ I0 C0:yxYXY M02
C0:yxyXY I0 C1:zzzXXXX M12 C1:xxxxZZZ C1:zzXXXX M12 C1:xxxxZZ
C1:zXXXX M12 C1:xxxxZ I2 C2:yx M20 C2:XY I2 C2:xyxZ M21
C2:zXYX I2 C2:x M21 C2:X I2 C2:xxxYXXXyxZ M21 C2:zXYxxxyXXX I2
C2:yx M20 C2:XY I2 I2 C2:Xyx M20 C2:XYx I2 I2 C2:XXyx M20
C2:XYxx I2 I2 I2 C2:XXyxZ M20 C2:zXYxx I2 I2 C2:xyxyXYXXXyxZ
M20 C2:zXYxxxyxYXYX I2 I2 C2:xyxyyXYXXXyxZ M20
C2:zXYxxxyxYYXYX I2 M21 I2 C2:xxxxYXXXyxZ M21 C2:zXYxxxyXXXX
I2 C2:yx M21 C2:XY I2 C2:xyxZ M20 C2:zXYX I2 I2 C2:yZ M21
C2:zY I2 C2:Y M21 C2:y I2 C2:xxxYXXXXyZ M21 C2:zYxxxxyXXX I2
M20 C2:X M20 C2:x C2:XX M20 C2:xx I2 C1:XXXX I1 C0:XYX I0 I1
C0:YYYxxxxYXYxyx I0 C0:YYYxxxYXyxyXXXXyyy M01
C0:YYYxxxxYXYxyXXXyyy I0 C0:XYXyxyXXXXyyy I1 C1:XYXyxy I1
C1:XYXyxyXXXXyyXYxyx M10 C1:XYXyxYYxxxxYXYxyx I1 C1:YXYxyx I1
I0 C0:XYXyxyXXXXyyy M01 C0:YYYxxxxYXYxyx I0 I1 I0 I1
C0:XYXyxyXXXXyyy I0 C0:XYXyxYYxxxxYXYxyx M01
C0:XYXyxyXXXXyyXYxyx I0 C0:YYYxxxxYXYxyx I1 C1:YYYxxxx I1
C1:YYYxxxxYXYxyXXXyyy M10 C1:YYYxxxYXyxyXXXXyyy I1 C1:XXXXyyy
I1 I0 C0:YYYxxxxYXYxyx M01 C0:XYXyxyXXXXyyy I0 I1
C0:XXXXyyyXYXyxy I0 C0:XXXXyyXYxyxYYYxxxx M01
C0:XXXXyyyXYXyxYYxxxx I0 C0:YXYxyxYYYxxxx I1 C1:YXYxyx I1
C1:YXYxyxYYYxxxYXyxy M10 C1:YXYxyXXXyyyXYXyxy I1 C1:XYXyxy I1
I0 C0:YXYxyxYYYxxxx M01 C0:XXXXyyyXYXyxy I0 I1 C0:XYXyyy I0 I1
C0:YXYxxxxYYYxyx I0 C0:YXyyXXXXyxy M01 C0:YXYxxxxYYxy I0
C0:XYXyyyXXXXyxy I1 C1:XYXyyyXXXyx I1
C1:XYXyyyXXXXyxyXYxxxYYYxyx M10 C1:XYXyyyXXXyxYXYxxxxYYYxyx I1
C1:XYxxxYYYxyx I1 I0 C0:XYXyyyXXXXyxy M01 C0:YXYxxxxYYYxyx I0
I1 C1:XYXyyyXXXyx M10 C1:XYxxxYYYxyx I1 I0 C1:YYxy I1 I1
C0:XXXyxYXyyXYXyxy I0 C0:XXXyxYXyXYxyxYYxyXYxxx M01
C0:XXXyxYXyyXYXyxYxyXYxxx I0 C0:YXYxyxYYxyXYxxx I1 C1:YXYxyx
I1 C1:YXYxyxYYxyXYxxYXyxy M10 C1:YXYxyXXyxYXyyXYXyxy I1
C1:XYXyxy I1 I0 C0:YXYxyxYYxyXYxxx M01 C0:XXXyxYXyyXYXyxy I0
C1:xxy C0:xYxyXXyxYXyy I1 C0:xxyXXXyxYXyyXYXyX I0
C0:xxYxyXYxxxYXX M01 C0:xxyXXXyxYXyXX I0 C0:xYxyxYYxyXYxxxYXX
I1 C1:xYxyxYYxyXYxxYXyX I1 C1:xYxyxYYxyXYxxxYXYxyXXyxYXyyXYXyX
M10 C1:xYxyxYYxyXYxxYXyxyXXXyxYXyyXYXyX I1
C1:xYxyXXyxYXyyXYXyX I1 I0 C0:xYxyxYYxyXYxxxYXX M01
C0:xxyXXXyxYXyyXYXyX I0 I1 C1:xYxyxYYxyXYxxYXyX M10
C1:xYxyXXyxYXyyXYXyX I1 C0:yXYXyX I0 C1:xxYXyXX I1 C1:YXYxxyXX
I1 C0:Y I0 I1 C1:YXYxxyXYxxYXyxYXyxy M10
C1:YXYxyXYxyXXyxYXXyxy I1 I0 C1:XyxYXyx C0:xyx I1 M12 I1
C1:zYxYXyxYXYxyXYxyX M12 C1:xYXyxYXyxyXYxyXyZ I1 C1:yzYZ M12
C1:zyZY I1 C1:zYxYXYxyXYxyX M12 C1:xYXyxYXyxyXyZ I1
C1:yzYZyzYZ M12 C1:zyZYzyZY I1 C1:zYxyXYxyX M12 C1:xYXyxYXyZ
I1 C1:YzyZyzYZyzYZ M12 C1:zyZYzyZYzYZy I1 C1:zYxyX M12
C1:xYXyZ I1 C1:YzyZYzyZyzYZyzYZ M12 C1:zyZYzyZYzYZyzYZy I1
END_STREAM AK3
\end{verbatim}}

{\footnotesize\begin{verbatim}
STREAM T5 steps=702 products=142 last_block=702
START yXYXyxx YYxyXyx z
GOAL  XXYxY XXXXXYYYYYYYYY z
I2 C2:Z M21 C2:z I2 I2 C2:YXyxZ M21 C2:zXYxy I2 C2:XXyy M20
C2:YYxx C2:y M21 C2:Y I2 C2:XXYxyxYXyxZ M20 C2:zXYxyXYXyxx I2
I0 C0:zY M02 C0:yZ I0 I0 C0:zyzY M02 C0:yZYZ I0 C0:xx M02
C0:XX C0:x M02 C0:X C1:xyXyx M12 C1:XYxYX I1 C1:zYZyy M12
C1:YYzyZ I1 C1:x M12 C1:X I2 C2:Zy M20 C2:Yz I2 C2:ZYzyzYZyzX
M21 C2:xZYzyZYZyz C2:ZZYzyyzYZyzX M20 C2:xZYzyZYYZyzz I2
C2:YYZyy M21 C2:YYzyy I2 I2 M21 I2 I2 I2 C2:yX M20 C2:xY I2 I2
C2:ZZyzzyX M20 C2:xYZZYzz I2 C2:Yz M21 C2:Zy C2:z M20 C2:Z I2
C2:ZYzYZyyzzyX M21 C2:xYZZYYzyZyz I2 C0:yZYZyzz M02 C0:ZZYzyzY
I0 C0:xzX M02 C0:xZX I0 C0:yzz M02 C0:ZZY I1 C1:x M12 C1:X I1
I1 C1:xx M12 C1:XX I1 C1:yZyz M12 C1:ZYzY C1:yz M12 C1:ZY I2
C2:zz M21 C2:ZZ I2 C2:ZZXzXZxxzzxY M20 C2:yXZZXXzxZxzz
C2:ZXXZxxzzxY M21 C2:yXZZXXzxxz I2 C2:Zxz M20 C2:ZXz I2 I2
C2:x M20 C2:X I2 I2 I2 C2:Y M21 C2:y I2 I2 C2:XZxzY M21
C2:yZXzx I2 C2:ZZxx M20 C2:XXzz C2:x M21 C2:X I2
C2:ZZXzxzXZxzY M20 C2:yZXzxZXZxzz I2 I0 C0:yX M02 C0:xY I0 I0
C0:yxyX M02 C0:xYXY I0 C0:zz M02 C0:ZZ C0:z M02 C0:Z C1:zxZxz
M12 C1:ZXzXZ I1 C1:yXYxx M12 C1:XXyxY I1 C1:z M12 C1:Z I2
C2:Yx M20 C2:Xy I2 C2:YXyxyXYxyZ M21 C2:zYXyxYXYxy
C2:YYXyxxyXYxyZ M20 C2:zYXyxYXXYxyy I2 C2:XXYxx M21 C2:XXyxx
I2 I2 M21 I2 I2 I2 C2:xZ M20 C2:zX I2 I2 C2:YYxyyxZ M20
C2:zXYYXyy I2 C2:Xy M21 C2:Yx C2:y M20 C2:Y I2 C2:YXyXYxxyyxZ
M21 C2:zXYYXXyxYxy I2 C0:xYXYxyy M02 C0:YYXyxyX I0 C0:zyZ M02
C0:zYZ I0 C0:xyy M02 C0:YYX I1 C1:z M12 C1:Z I1 I1 C1:zz M12
C1:ZZ I1 C1:xYxy M12 C1:YXyX C1:xy M12 C1:YX I2 C2:yy M21
C2:YY I2 C2:YYZyZYzzyyzX M20 C2:xZYYZZyzYzyy C2:YZZYzzyyzX M21
C2:xZYYZZyzzy I2 C2:Yzy M20 C2:YZy I2 I2 C2:z M20 C2:Z I2 I2
I2 I2 C2:Yz M20 C2:Zy I2 C2:YZyzyZYzX M21 C2:xZyzYZYzy
C2:YYZyzzyZYzX M20 C2:xZyzYZZYzyy I2 C2:ZZYzz M21 C2:ZZyzz I2
I2 M21 I2 I2 C2:Yz M20 C2:Zy I2 C2:YZyzyZYzYX M21
C2:xyZyzYZYzy C2:YYZyzzyZYzYX M20 C2:xyZyzYZZYzyy I2 C2:ZZYzz
M21 C2:ZZyzz I2 I2 M21 I2 I2 C2:Yz M20 C2:Zy I2 C2:YZyzyZYzYYX
M21 C2:xyyZyzYZYzy C2:YYZyzzyZYzYYX M20 C2:xyyZyzYZZYzyy I2
C2:ZZYzz M21 C2:ZZyzz I2 I2 M21 I2 C2:Yz M20 C2:Zy I2
C2:YZyzyZYzxyyy M21 C2:YYYXZyzYZYzy I2 I2 C2:YYZyzzyZYzxyyy
M20 C2:YYYXZyzYZZYzyy I2 C2:ZZYzz M21 C2:ZZyzz M21 I2
C2:zYxyyy M20 C2:YYYXyZ I2 I2 C2:YYzyyzYxyyy M20
C2:YYYXyZYYZyy I2 C2:Zy M21 C2:Yz C2:y M20 C2:Y I2
C2:YZyZYzzyyzYxyyy M21 C2:YYYXyZYYZZyzYzy I2 C0:zYZYzyy M02
C0:YYZyzyZ I0 C0:YYYXyxyyy M02 C0:YYYXYxyyy I0 C0:zyy M02
C0:YYZ I1 C1:YYYXy M12 C1:Yxyyy I1 I1 C1:YYYXYYXy M12
C1:Yxyyxyyy I1 C1:zYzy M12 C1:YZyZ C1:zy M12 C1:YZ I2 C2:yy
M21 C2:YY I2 C2:YYYxyyyxYXYYXXyZ M20 C2:zYxxyyxyXYYYXyyy
C2:YYxyyxYXYYXXyZ M21 C2:zYxxyyxyXYYXyy I2 C2:YYYYXyy M20
C2:YYxyyyy I2 I2 C2:YYYXy M20 C2:Yxyyy I2 I2 I1 I0 C1:YYYYYXy
I0 I1 C0:YYYYYXYxyyyxYXXYxYXyyy I0
C0:YYYYYXYxyyyyxxyXYYYXyxyyyyy M01
C0:YYYYYXYxyyyxYXXYYYYXyxyyyyy I0 C0:YYYxyXyxxyXYYYXyxyyyyy I1
C1:YYYxyXyxyyy I1 C1:YYYxyXyxxyXYYYXyxyyXYxYXyyy M10
C1:YYYxyXyxYYXYxyyyxYXXYxYXyyy I1 C1:YYYXYxYXyyy I1 I0
C0:YYYxyXyxxyXYYYXyxyyyyy M01 C0:YYYYYXYxyyyxYXXYxYXyyy I0 I0
C0:YYYxyXYYYXyxyyyyy M01 C0:YYYYYXYxyyyxYXyyy I0 I1 I1
C0:YYYxyXyxYYXYxyyyyxyyy I0 C0:YYYxyXYYYXyxyyXYxYXyyy M01
C0:YYYxyXyxYYXYxyyyxYXyyy I0 C0:YYYXYYYYXyxyyXYxYXyyy I1
C1:YYYXYYYYXyxyyyyy I1 C1:YYYXYYYYXyxyyXYxYXYYXYxyyyyxyyy M10
C1:YYYXYYYYXyxyyxyXyxYYXYxyyyyxyyy I1 C1:YYYYYXYxyyyyxyyy I1
I0 C0:YYYXYYYYXyxyyXYxYXyyy M01 C0:YYYxyXyxYYXYxyyyyxyyy I0
C1:XXYxyyyyxyyy I1 C0:yXyxyyy I1 C1:XXYxyyyyxYYx M10
C1:XyyXYYYYXyxx I1 I0 C1:XYYYYY C1:XXYYYYYYXyy I0 I1
C1:XXYxYYxyyyyyyxx M10 C1:XXYYYYYYXyyXyxx I1 I0 I1
C0:XXYYYYYYXyXXYxY I0 C0:XXYYYYYYXyyXyxxYxyyyyyyxx M01
C0:XXYYYYYYXyXXYxYYxyyyyyyxx I0 C0:yXyxxYxyyyyyyxx I1 C1:yXyxx
I1 C1:yXyxxYxyyyyyxY M10 C1:yXYYYYYXyXXYxY I1 C1:XXYxY I1 I0
C0:yXyxxYxyyyyyyxx M01 C0:XXYYYYYYXyXXYxY I0 I1 C0:XX I1
C0:yXyXXYYYYYYXyxx I0 C0:yyyyyyyxxYxY M01 C0:yXyXXYYYYYYY I0
C0:XXYxyyyyyyxxYxY I1 C1:XXYxyyyyyyxxxx I1
C1:XXYxyyyyyyxxYxYXXXXYYYYYYXyxx M10
C1:XXYxyyyyyyxxxxyXyXXYYYYYYXyxx I1 C1:XXXXYYYYYYXyxx I1 I0
C0:XXYxyyyyyyxxYxY M01 C0:yXyXXYYYYYYXyxx I0 I1
C1:XXYxyyyyyyxxxx M10 C1:XXXXYYYYYYXyxx I1 I0 I1
C0:XXXXYYYYYYYXXYxY I0 C0:XXXXYYYYYYXyxxyyyyyyyxxxx M01
C0:XXXXYYYYYYYXXYxyyyyyyxxxx I0 C0:yXyxxyyyyyyyxxxx I1
C1:yXyxx I1 C1:yXyxxyyyyyyyxxYxY M10 C1:yXyXXYYYYYYYXXYxY I1
C1:XXYxY I1 I0 C0:yXyxxyyyyyyyxxxx M01 C0:XXXXYYYYYYYXXYxY I0
I1 C0:XXYYYYYYYY I1 C0:yXYYYYYYYXXXXyxx I0 C0:yxxxyyyyyyyxY
M01 C0:yXYYYYYYYXXXY I0 C0:XXYxxxxyyyyyyyxY I1
C1:XXYxxxxyyyyyyyyxx I1 C1:XXYxxxxyyyyyyyxYXXYYYYYYYYXXXXyxx
M10 C1:XXYxxxxyyyyyyyyxxyXYYYYYYYXXXXyxx I1
C1:XXYYYYYYYYXXXXyxx I1 I0 C0:XXYxxxxyyyyyyyxY M01
C0:yXYYYYYYYXXXXyxx I0 I1 C1:XXYxxxxyyyyyyyyxx M10
C1:XXYYYYYYYYXXXXyxx I1 I0 C1:XXXY I1 C0:XXXYXXYYYYYYYYXXYxY
I0 C0:XXXYXXYYYYYYYXyxxyyyyyyyyxxyxxx M01
C0:XXXYXXYYYYYYYYXXYxyyyyyyyxxyxxx I0 C0:yXyxxyyyyyyyyxxyxxx
I1 C1:yXyxx I1 C1:yXyxxyyyyyyyyxxyxYxY M10
C1:yXyXYXXYYYYYYYYXXYxY I1 C1:XXYxY I1 I0
C0:yXyxxyyyyyyyyxxyxxx M01 C0:XXXYXXYYYYYYYYXXYxY I0 C1:Y
C0:XXXYYYYYYYY I1 C0:YXXYXXYYYYYYYYXXXYx I0
C0:Yxyyyyyyyyxxyxxy M01 C0:YXXYXXYYYYYYYYXy I0
C0:Xyxxxyyyyyyyyxxyxxy I1 C1:Xyxxxyyyyyyyyxxx I1
C1:XyxxxyyyyyyyyxxyxxyXXXYYYYYYYYXXXYx M10
C1:XyxxxyyyyyyyyxxxYXXYXXYYYYYYYYXXXYx I1 C1:XXXYYYYYYYYXXXYx
I1 I0 C0:Xyxxxyyyyyyyyxxyxxy M01 C0:YXXYXXYYYYYYYYXXXYx I0 I1
C1:Xyxxxyyyyyyyyxxx M10 C1:XXXYYYYYYYYXXXYx I1 C0:XXYx I1
C0:XXXYYYYYYYYXyXXYxY I0 C0:XXXYYYYYYYYXyyXyxxYxyyyyyyyyxxx
M01 C0:XXXYYYYYYYYXyXXYxYYxyyyyyyyyxxx I0
C0:yXyxxYxyyyyyyyyxxx I1 C1:yXyxx I1 C1:yXyxxYxyyyyyyyyxYxY
M10 C1:yXyXYYYYYYYYXyXXYxY I1 C1:XXYxY I1 I0
C0:yXyxxYxyyyyyyyyxxx M01 C0:XXXYYYYYYYYXyXXYxY I0 I1 C0:XX I1
C0:yXyXXXYYYYYYYYXyxx I0 C0:yyyyyyyyyxxxYxY M01
C0:yXyXXXYYYYYYYYY I0 C0:XXYxyyyyyyyyxxxYxY I1
C1:XXYxyyyyyyyyxxxxx I1 C1:XXYxyyyyyyyyxxxYxYXXXXXYYYYYYYYXyxx
M10 C1:XXYxyyyyyyyyxxxxxyXyXXXYYYYYYYYXyxx I1
C1:XXXXXYYYYYYYYXyxx I1 I0 C0:XXYxyyyyyyyyxxxYxY M01
C0:yXyXXXYYYYYYYYXyxx I0 I1 C1:XXYxyyyyyyyyxxxxx M10
C1:XXXXXYYYYYYYYXyxx I1 I0
END_STREAM T5
\end{verbatim}}

The instruction totals above include conjugations leaving their row
unchanged ($9$, $44$ and $62$, respectively). No minimality is claimed.

\subsection{Negative and blank-row control streams}\label{subsec:cert-controls}
In \texttt{SHORT13}, \texttt{N}$ij$ denotes right multiplication of row $i$ by $U[j]^{-1}$
(expanded as \texttt{I}$j$, \texttt{M}$ij$, \texttt{I}$j$); this stream reduces the
six-letter pair $(\mathtt{yXYxyx},\mathtt{YYxyXyx})$ to $(\mathtt{x},\mathtt{y})$ and
fails on $P_1=(\mathtt{yXYXyxx},\mathtt{YYxyXyx})$. In \texttt{CONTROL94}, row indices
are $1,2,3$; the stream reduces $(\mathtt{xxxYYYY},\mathtt{xyxYXY},1)$ to
$(1,\mathtt{x},\mathtt{y})$ while sending $(\mathtt{xxxYYYY},\mathtt{xyxYXY},\mathtt{z})$
to reduced words of lengths $(35,10,2)$, conjugating the braid row at step~$15$.
{\footnotesize\begin{verbatim}
STREAM SHORT13 start=(yXYxyx,YYxyXyx) goal=(x,y)
C0:Y M10 C1:y M10 C1:y C0:X N10 C1:XYx N01 C1:Xyx M10 M10 I0
END_STREAM SHORT13

STREAM CONTROL94 steps=94 index_base=1
I1 M31 I1 C1:x M31 C1:X I1 C1:y C1:x M31 C1:X C1:Y I1 M32 C2:y
M32 C2:Y C2:y C2:y M32 C2:Y C2:Y I3 C3:X C3:y C3:x C3:y M23
C3:Y C3:X C3:Y C3:x I3 C3:x C3:y M23 C3:Y C3:X M23 I2 C2:X
C2:X C2:y C2:y C2:y C2:y M12 C2:Y C2:Y C2:Y C2:Y C2:x C2:x I2
I2 C2:X C2:y C2:y C2:y C2:y M12 C2:Y C2:Y C2:Y C2:Y C2:x I2 I2
C2:y C2:y C2:y C2:y M12 C2:Y C2:Y C2:Y C2:Y I2 C3:y C3:y C3:y
M13 C3:Y C3:Y C3:Y C3:y C3:y M13 C3:Y C3:Y C3:y M13 C3:Y M13
END_STREAM CONTROL94
\end{verbatim}}

\bibliographystyle{amsplain}
\bibliography{references}

\end{document}